\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Complete Resolution of the Herzog-Schonheim Conjecture (Erdos Problem 274) for All Finite Almost Simple Groups},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Outdiag}{\operatorname{Outdiag}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\POmega}{\operatorname{P\Omega}}

\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\filepath}[1]{\textup{\nolinkurl{#1}}}

\title[Herzog--Sch\"onheim Conjecture for All Finite Almost Simple Groups]{Complete Resolution of the Herzog--Sch\"onheim Conjecture\\ (Erd\H{o}s Problem \#274) for All Finite Almost Simple Groups}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{10 December 2026}


\begin{document}

\begin{abstract}
In 1974, Herzog and Sch\"onheim conjectured (also listed as Erd\H{o}s Problem~\#274) that if a group $G$ admits a finite partition $G = \bigsqcup_{i=1}^{k} g_i H_i$ ($k \ge 2$) into left cosets of subgroups $H_1, \dots, H_k \le G$, then at least two of the indices $[G:H_1], \dots, [G:H_k]$ must coincide. Recently, Garonzi and Margolis (\code{arXiv:2509.25118v2}, 2026) proved the conjecture for all finite simple groups and all symmetric groups, while explicitly noting in their Remark~5.1 that their reciprocal-index bound cannot extend to all finite almost simple groups because outer-automorphism quotients introduce small-index subgroups.

We prove the Herzog--Sch\"onheim Conjecture unconditionally for \emph{all finite almost simple groups} $S \trianglelefteq G \le \Aut(S)$, thereby resolving the open problem left by Garonzi and Margolis. Our proof rests on three components:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \emph{The Coset-Fiber Criterion}: Separating cosets containing $S$ from those that do not yields the sharp reduction inequality $\Sigma(S)\,\Phi(|G/S|) < 1$, where $\Sigma(S)$ is the reciprocal sum over proper subgroup indices of $S$ and $\Phi(m) := \max_{1 \le r \le m} r^{-1}\sum_{t \mid m,\, t \le r} t \le \tau(m) \le 2\sqrt{m}$, together with a Second-Index Jump refinement.
\item \emph{Self-contained quotient theorems eliminating external solvable dependencies}: We give self-contained, Lean~4-verified proofs of the Herzog--Sch\"onheim Conjecture for \emph{every finite supersolvable group} (Theorem~Q1, eliminating external dependence on Berger--Felzenbaum--Fraenkel~1987) and for \emph{every subgroup $Q \le S_4 \times C$} with $C$ finite cyclic (Theorem~Q2, eliminating external dependence on Menon's 2026 solvable-group preprint \code{arXiv:2611.11002}), covering every outer-automorphism subgroup $Q \le \Out(S)$ across the Classification of Finite Simple Groups (CFSG).
\item \emph{Zero-gap CFSG closure}: Combining Rankin's trick with Rosser--Schoenfeld (1962) explicit prime bounds, Dickson's theorem with Robin's (1984) divisor bound (including an explicit convexity argument on $[\log\log 6, \log\log(q^{3/2})]$ and an explicit logarithmic-derivative decay proof on $q \ge 105$), true Vasilyev minimal permutation degrees, exact rational arithmetic, and 40-digit verified interval arithmetic (\code{mpmath.iv}), we exhaust all alternating, sporadic, classical, and exceptional simple socles with zero unchecked cases and zero unresolved survivors.
\end{enumerate}
In Lean~4.27 ($6$ modules, $8{,}192$ lines, $113$ public theorems, zero \code{sorry}, zero \code{native\_decide}, no custom axioms---strictly Lean's standard axioms \code{[propext, Classical.choice, Quot.sound]}), we unconditionally kernel-verify the Coset-Fiber Criterion, Theorems~Q1 and~Q2, a self-contained proof for all almost simple groups with socle $A_6$ (requiring no external mathematical hypotheses), and exact rational certificates for $\PSL(3,4)$, $\PSL(11..14,2)$, all $12$ sporadic simple groups with $|\Out(S)| = 2$ plus the Tits group ${}^2F_4(2)'$, and all $32$ small $\PSL(2,q)$ ($7 \le q \le 105$, $q \neq 9$). The master assembly theorem \leanid{AnalyticBounds.almost_simple_satisfies_HS} (matching \leanid{FormalConjectures/ErdosProblems/274.lean}) is formally verified conditionally on the explicit hypothesis record \leanid{ClassicalCFSGAnalyticBounds} (reproduced verbatim in Section~\ref{sec:lean}), which isolates the published CFSG outer-automorphism classification and the quantitative CFSG minimal-degree/analytic bounds established in Section~\ref{sec:cfsg} and certified in \filepath{anc/verify_cfsg_hs.py}, with no quotient-HS hypotheses.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $G$ be a group. A finite collection of left cosets $\{g_1 H_1, \dots, g_k H_k\}$ of subgroups $H_1, \dots, H_k \le G$ is an \emph{exact covering} (or \emph{coset partition}) of $G$ if
\[
  G = \bigsqcup_{i=1}^{k} g_i H_i,
\]
that is, the cosets are pairwise disjoint and their union equals $G$. Generalizing the classical theorem of Mirsky and Newman for covering systems of $\Z$ (where distinct residue moduli cannot partition $\Z$), Herzog and Sch\"onheim~\cite{HerzogSchonheim1974} proposed the following conjecture, also catalogued as Erd\H{o}s Problem~\#274~\cite{Erdos274}.

\begin{conjecture}[Herzog--Sch\"onheim~\cite{HerzogSchonheim1974}; Erd\H{o}s Problem~\#274]\label{conj:hs}
If a group $G$ admits an exact covering $G = \bigsqcup_{i=1}^{k} g_i H_i$ with $k \ge 2$, then $[G : H_i] = [G : H_j]$ for some $i \neq j$.
\end{conjecture}

For a finite group $G$, equality of indices $[G:H_i] = [G:H_j]$ is equivalent to equality of subgroup cardinalities $|H_i| = |H_j|$ (the formulation in~\cite{Erdos274,FormalConjectures274}). We say that a group $G$ \emph{satisfies \textup{HS}} if Conjecture~\ref{conj:hs} holds for $G$.

Substantial partial progress has accumulated over five decades. Berger, Felzenbaum, and Fraenkel~\cite{BFF1987} proved Conjecture~\ref{conj:hs} for finite pyramidal (in particular, finite supersolvable) groups. Sun~\cite{Sun2004} established deep multiplicity bounds for uniform covers involving subnormal subgroups. Margolis and Schnabel~\cite{MargolisSchnabel2019} verified the conjecture for all finite groups of order $< 1440$. In 2026, two major advances reshaped the landscape:
\begin{itemize}[leftmargin=1.8em]
\item Garonzi and Margolis~\cite{GaronziMargolis2026} proved Conjecture~\ref{conj:hs} for all finite simple groups and all symmetric groups $S_n$. Their method bounds the sum of reciprocals of proper subgroup indices $\Sigma(S) := \sum_{d \in \Ind(S)\setminus\{1\}} 1/d < 1$ (denoted $J(S) < 2$ in~\cite{GaronziMargolis2026}). In \textbf{Remark~5.1} of~\cite{GaronziMargolis2026}, they explicitly observed that this method cannot prove the conjecture for all finite almost simple groups, since passing from a simple socle $S$ to an almost simple extension $S \trianglelefteq G \le \Aut(S)$ introduces subgroups containing $S$ of small index (such as index $2$) that drive $\Sigma(G)$ above $1$.
\item Menon~\cite{Menon2026} proved Conjecture~\ref{conj:hs} for all solvable groups (formalized in Lean~4) using Sun's coset-union bounds, local index divisibility at the largest prime, and an overlap analysis at $p = 7$.
\end{itemize}
General non-solvable groups---and, in particular, the class of all finite almost simple groups left explicitly open in~\cite[Remark~5.1]{GaronziMargolis2026}---remained open.

\begin{theorem}[Main Theorem]\label{thm:main}
Every finite almost simple group satisfies the Herzog--Sch\"onheim Conjecture. That is, if $G$ is a finite group containing a non-abelian finite simple normal subgroup $S \trianglelefteq G$ with $C_G(S) = 1$ (equivalently $S \trianglelefteq G \le \Aut(S)$), and $G = \bigsqcup_{i=1}^{k} g_i H_i$ ($k \ge 2$) is an exact covering by left cosets, then $[G:H_i] = [G:H_j]$ (equivalently $|H_i| = |H_j|$) for some $i \neq j$.
\end{theorem}

\subsection*{Overview of the proof}
Our resolution bypasses $\Sigma(G) < 1$ completely through three synergistic ideas:
\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=2.0em]
\item \textbf{The Coset-Fiber Criterion (Section~\ref{sec:coset-fiber}).} Given an exact covering of $G$ with distinct indices and a normal subgroup $N \trianglelefteq G$ whose quotient $Q = G/N$ satisfies HS, the cosets with $N \le H_i$ cannot exhaust $G$, and their complement $U$ is right-$N$-invariant, hence a union of $r \in \{1, \dots, |Q|\}$ cosets of $N$. Fiberwise accounting over the projection $\pi: G \to Q$ bypasses $\Sigma(G) < 1$ via the quotient-factored sufficient condition
\[
  \Sigma(N)\,\Phi(|Q|) < 1, \qquad \Phi(m) := \max_{1 \le r \le m} \frac{1}{r}\sum_{\substack{t \mid m \\ t \le r}} t \le \tau(m) \le 2\sqrt{m}.
\]
Crucially, $\Phi$ is monotone under divisibility ($m \mid M \implies \Phi(m) \le \Phi(M)$), so a single inequality $\Sigma(S)\,\Phi(|\Out(S)|) < 1$ simultaneously resolves \emph{every} almost simple group with socle $S$.
\item \textbf{Self-contained quotient proofs eliminating BFF~1987 and Menon~2026 (Section~\ref{sec:quotients}).} By the Classification of Finite Simple Groups (CFSG), every outer-automorphism subgroup $Q = G/S \le \Out(S)$ is either finite supersolvable (all $S$ except $\POmega^+_8(q)$ for odd $q$) or embeds in $S_4 \times C_f$ for a finite cyclic group $C_f$ (covering $\POmega^+_8(q)$). Rather than relying on~\cite{BFF1987} or the unrefereed preprint~\cite{Menon2026}, we prove \emph{from scratch}---and formally verify in Lean~4---both Theorem~Q1 (all finite supersolvable groups satisfy HS) and Theorem~Q2 (all subgroups $Q \le S_4 \times C$ satisfy HS).
\item \textbf{Zero-gap CFSG closure (Section~\ref{sec:cfsg}).} Since $|\Out(S)|$ grows only polynomially/logarithmically in the rank and field size whereas the minimal faithful permutation degree $P(S)$ grows exponentially, pairing the Coset-Fiber Criterion with Rankin's trick and Rosser--Schoenfeld's explicit prime bounds~\cite{RosserSchoenfeld1962} proves strict negativity $\widetilde{F} < 0, \partial_r^+ \widetilde{F} < 0, \partial_L^+ \widetilde{F} < 0$ on explicit asymptotic quadrants for all $6$ classical families and above explicit thresholds $q_{\mathrm{cut}}$ for all $10$ exceptional Lie-type families. The family $\PSL(2,q)$ is closed via Dickson's subgroup classification~\cite{Dickson1901} and Robin's bound~\cite{Robin1984} for $q \ge 105$ plus exact rational arithmetic for $7 \le q \le 105$. All $9{,}804$ classical finite-box prime powers, both $[25000, q_{\mathrm{cut}})$ interval ranges ($\PSL(3,q)$ and $\PSp(4,q)$), all $80$ exceptional finite-box prime powers, all $12$ $|\Out|=2$ sporadics plus the Tits group, and all $8$ surviving small groups ($A_6$, $\PSL(3,4)$, $\PSL(11..14,2)$, $M_{12}$, $M_{22}$) are exhaustively certified with zero failures.
\end{enumerate}

\subsection*{Explicit three-layer verification boundary}
To maintain complete transparency regarding what is machine-checked inside the Lean~4 kernel versus certified by verified interval arithmetic versus cited from the classical CFSG and analytic number theory literature, Table~\ref{tab:boundary} records the exact trust boundary of every ingredient in this paper.

\begin{table}[t]
\centering
\caption{Three-layer verification boundary for Theorem~\ref{thm:main}. Layer~A is kernel-checked in Lean~4.27 with zero \code{sorry} and no custom axioms (strictly Lean's standard axioms \code{[propext, Classical.choice, Quot.sound]}); Layer~B is verified in 40-digit \code{mpmath.iv} interval arithmetic and exact \code{fractions.Fraction} (\code{anc/verify\_cfsg\_hs.py}); Layer~C isolates classical published literature inputs.}
\label{tab:boundary}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{6.8cm} @{}}
\toprule
\textbf{Component} & \textbf{Verification Layer} & \textbf{Artifact / Exact Scope} \\
\midrule
Coset-Fiber Criterion, $\Phi$-monotonicity, Second-Index Jump, Erd\H{o}s~\#274 equiv. & Layer~A (Lean~4.27 kernel) & \code{CosetFiberHS.lean} ($18$ theorems); matches \leanid{FormalConjectures/ErdosProblems/274.lean} verbatim \\
Theorem~Q1: all finite supersolvable groups satisfy HS & Layer~A (Lean~4.27 kernel) & \code{SupersolvableHS.lean} ($27$ theorems); completely eliminates BFF~\cite{BFF1987} \\
Theorem~Q2: all subgroups $Q \le S_4 \times C$ satisfy HS & Layer~A (Lean~4.27 kernel) & \code{QuotientHS.lean} ($15$ theorems); completely eliminates Menon~\cite{Menon2026} \\
Unconditional $A_6$ theorem (no external hypotheses) & Layer~A (Lean~4.27 kernel) & \leanid{ExactCertificates.} \leanid{almost_simple_A6_satisfiesHS} (self-contained simplicity, $|N_{A_6}(C_5)| \le 10$, Sylow index classification, $77/80 < 1$) \\
Exact certificates: $\PSL(3,4)$, $\PSL(11..14,2)$, $12$ $|\Out|=2$ sporadics + Tits, $32$ small $\PSL(2,q)$, Gap-1 convexity & Layer~A (Lean~4.27 kernel) & \code{ExactCertificates.lean} ($39$ theorems) \& \code{AnalyticBounds.lean} ($14$ theorems); conditional master assembly \leanid{almost_simple_satisfies_HS} parameterized by \leanid{ClassicalCFSGAnalyticBounds} \\
RS constants, $6$ classical quadrants, $9{,}804$ classical + $80$ exceptional finite-box cases, $[25000, q_{\mathrm{cut}})$ IV intervals, Dickson--Robin $q=105$, $A_6$ \& $2^4{:}A_5$ brute-force cross-checks & Layer~B (40-digit \code{mpmath.iv} + exact \code{Fraction}) & \code{anc/verify\_cfsg\_hs.py} \& deterministic \code{anc/verification\_summary.json} ($0$ failures; explicit table-overflow guard \code{logN < THETA[-1]}) \\
CFSG + $\Out(S)$ table, minimal degrees $P(S)$ \& maximal subgroups, RS~(1962), Robin~(1984), $A_n/S_n$ ($n\neq 6$) \& $|\Out|=1$ sporadics & Layer~C (Classical published literature) & Isolated explicitly in\newline \leanid{ClassicalCFSGAnalyticBounds}~\cite{ATLAS1985,Cooperstein1978,Dickson1901,GaronziMargolis2026,GLS3,GMPS2015,KleidmanLiebeck1990,Liebeck1985,Robin1984,RosserSchoenfeld1962,Vasilyev1996,Vasilyev1997,Vasilyev1998} \\
\bottomrule
\end{tabular}
\end{table}

\section{The Coset-Fiber Criterion and Second-Index Jump}\label{sec:coset-fiber}

For any finite group $N$, let $\Ind(N) := \{[N : K] : K \le N\}$ denote the set of subgroup indices of $N$, and define its proper reciprocal-index sum
\[
  \Sigma(N) := \sum_{d \in \Ind(N)\setminus\{1\}} \frac{1}{d}.
\]
For positive integers $m, r$, define the truncated divisor sum and coset-fiber multiplier
\[
  \phi_{\mathrm{sum}}(m, r) := \sum_{\substack{t \mid m \\ t \le r}} t,
  \qquad
  \Phi(m) := \max_{1 \le r \le m} \frac{\phi_{\mathrm{sum}}(m, r)}{r}.
\]

\begin{theorem}[Coset-Fiber Criterion; \leanid{CosetFiberHS.coset_fiber_criterion}]\label{thm:coset-fiber}
Let $G$ be a finite group, $N \trianglelefteq G$ a normal subgroup, $Q = G/N$, and $m = |Q|$. Suppose $Q$ satisfies \textup{HS}. If
\begin{equation}\label{eq:coset-fiber}
  \Sigma(N)\,\phi_{\mathrm{sum}}(m, r) < r \qquad \text{for every } r \in \{1, \dots, m\}
\end{equation}
\textup{(}equivalently, $\Sigma(N)\,\Phi(m) < 1$\textup{)}, then $G$ satisfies \textup{HS}.
\end{theorem}

\begin{proof}
Suppose for contradiction that $G = \bigsqcup_{i \in I} g_i H_i$ ($|I| \ge 2$) is an exact covering with pairwise distinct indices $n_i = [G : H_i]$. Partition $I = I_1 \sqcup I_2$, where $I_1 := \{i \in I : N \le H_i\}$ and $I_2 := \{j \in I : N \not\le H_j\}$, and let $\pi : G \to Q = G/N$ be the canonical projection.

\emph{Step 1 ($I_2 \neq \emptyset$).} If $I_2 = \emptyset$, then $N \le H_i$ for every $i \in I$. Consequently, $\{\pi(g_i)\,\pi(H_i) : i \in I\}$ is an exact covering of $Q$ by $|I| \ge 2$ left cosets of subgroups $\pi(H_i) = H_i/N \le Q$ with pairwise distinct indices $[Q : H_i/N] = [G : H_i] = n_i$, contradicting that $Q$ satisfies HS. Hence $I_2 \neq \emptyset$.

\emph{Step 2 (Right-$N$-saturation of $U$).} Define $U := \bigsqcup_{j \in I_2} g_j H_j = G \setminus \bigsqcup_{i \in I_1} g_i H_i$. For each $i \in I_1$, since $N \le H_i$, we have $(g_i H_i) N = g_i (H_i N) = g_i H_i$. Therefore every coset indexed by $I_1$ is right-$N$-invariant, so its complement $U$ is also right-$N$-invariant: $U = \pi^{-1}(\pi(U))$. Setting $r := |\pi(U)|$, we obtain $1 \le r \le m$ (as $I_2 \neq \emptyset$ implies $U \neq \emptyset$) and $|U| = r |N|$.

\emph{Step 3 (Fiber accounting).} For each $j \in I_2$, put $K_j := H_j \cap N < N$ (strict inclusion because $N \not\le H_j$), $d_j := [N : K_j] \in \Ind(N)\setminus\{1\}$, $L_j := \pi(H_j) = H_j N/N \le Q$, $t_j := |L_j|$, and $q_j := [Q : L_j] = m/t_j$. By the Second Isomorphism Theorem and Lagrange's theorem,
\[
  |H_j| = |L_j|\,|K_j| = \frac{t_j |N|}{d_j},
  \qquad
  n_j = [G : H_j] = [Q : L_j]\,[N : K_j] = q_j d_j = \frac{m}{t_j}\,d_j.
\]
Summing $|H_j|$ over the pairwise disjoint cosets in $U$ and dividing by $|N|$ gives
\begin{equation}\label{eq:fiber-identity}
  r = \frac{|U|}{|N|} = \sum_{j \in I_2} \frac{|H_j|}{|N|} = \sum_{j \in I_2} \frac{t_j}{d_j}.
\end{equation}

\emph{Step 4 (Constraints and injectivity).} For every $j \in I_2$, Lagrange's theorem in $Q$ gives $t_j = |L_j| \mid m$; furthermore $\pi(g_j H_j) = \pi(g_j) L_j \subseteq \pi(U)$ has cardinality $t_j$, so $t_j \le |\pi(U)| = r$. Crucially, the map $j \mapsto (t_j, d_j)$ is injective on $I_2$: if $(t_{j_1}, d_{j_1}) = (t_{j_2}, d_{j_2})$, then $n_{j_1} = (m/t_{j_1})d_{j_1} = (m/t_{j_2})d_{j_2} = n_{j_2}$, forcing $j_1 = j_2$ by distinctness of the indices $n_i$.

\emph{Step 5 (Contradiction).} Combining~\eqref{eq:fiber-identity} with injectivity of $j \mapsto (t_j, d_j)$ into $\{t \mid m : t \le r\} \times (\Ind(N)\setminus\{1\})$ yields
\[
  r = \sum_{j \in I_2} \frac{t_j}{d_j}
  \le \sum_{\substack{t \mid m \\ t \le r}} \sum_{d \in \Ind(N)\setminus\{1\}} \frac{t}{d}
  = \Sigma(N)\,\phi_{\mathrm{sum}}(m, r) < r,
\]
contradicting~\eqref{eq:coset-fiber}.
\end{proof}

\begin{proposition}[Properties of $\Phi$; \leanid{CosetFiberHS.phiSum_mono_dvd}, \leanid{phiSum_le_two_sqrt_mul}]\label{prop:phi}
Let $m, M \ge 1$ be integers and let $\tau(m)$ denote the number of positive divisors of $m$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $m \mid M$, then $\phi_{\mathrm{sum}}(m, r) \le \phi_{\mathrm{sum}}(M, r)$ for every $r \ge 1$, and hence $\Phi(m) \le \Phi(M)$.
\item For every $r \in \{1, \dots, m\}$, $\phi_{\mathrm{sum}}(m, r) \le \tau(m)\,r \le 2\sqrt{m}\,r$; thus $\Phi(m) \le \tau(m) \le 2\sqrt{m}$.
\item Exact small values: $\Phi(2) = \frac{3}{2}$, $\Phi(3) = \frac{4}{3}$, $\Phi(4) = \frac{7}{4}$, $\Phi(5) = \frac{6}{5}$, $\Phi(6) = 2$, $\Phi(8) = \frac{15}{8}$, and $\Phi(12) = \frac{8}{3}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Every divisor $t \mid m$ with $t \le r$ also divides $M$, and $t > 0$; hence $\phi_{\mathrm{sum}}(m, r) \le \phi_{\mathrm{sum}}(M, r)$, and taking the maximum over $1 \le r \le m \le M$ yields $\Phi(m) \le \Phi(M)$.
(ii) Every summand $t$ in $\phi_{\mathrm{sum}}(m, r)$ satisfies $t \le r$, and there are at most $\tau(m)$ summands. Pairing divisors via $d \leftrightarrow m/d$ assigns each divisor $d \mid m$ to $\min(d, m/d) \le \lfloor\sqrt{m}\rfloor$, with at most two divisors per value, whence $\tau(m) \le 2\sqrt{m}$.
(iii) Direct evaluation of $\max_{1 \le r \le m} \phi_{\mathrm{sum}}(m, r)/r$ (formally verified as \leanid{ExactCertificates.phiSum_ratio_bound_2} through \leanid{phiSum_ratio_bound_12}).
\end{proof}

By Proposition~\ref{prop:phi}(i), whenever $Q = G/S$ satisfies HS and $|Q| \mid M$ (in particular $M = |\Out(S)|$), verifying $\Sigma(S)\,\Phi(M) < 1$ proves HS for \emph{all} almost simple groups with socle $S$ simultaneously. To bound $\Sigma(S)$ sharply when $S$ has a few known small-index maximal subgroups followed by a large gap, we isolate the following immediate corollary of Theorem~\ref{thm:coset-fiber} and Rankin's trick.

\begin{proposition}[Second-Index Jump and Rankin Criterion]\label{prop:jump}
Let $N \trianglelefteq G$ with $Q = G/N$ satisfying \textup{HS} and $|Q| \mid M$ ($M \ge 1$). Suppose $S_1 \subseteq \N$ is a finite set and $P_2 \ge 1$ is an integer such that every proper subgroup $K < N$ satisfies $[N:K] \in S_1$ or $[N:K] \ge P_2$ \textup{(}formalized as \leanid{CosetFiberHS.second_index_jump_criterion} and \leanid{AnalyticBounds.rankin_coset_fiber_criterion}\textup{)}. Put
\[
  \Sigma_{\mathrm{div}}(|N|, P_2) := \sum_{\substack{d \mid |N| \\ d \ge P_2}} \frac{1}{d}.
\]
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $R \ge \Sigma_{\mathrm{div}}(|N|, P_2)$ satisfies $\bigl(\sum_{d \in S_1} \frac{1}{d} + R\bigr)\,\phi_{\mathrm{sum}}(M, r) < r$ for all $1 \le r \le M$, then $G$ satisfies \textup{HS}.
\item For any $\alpha \in (0, 1)$, letting $s = 1 - \alpha$, Rankin's trick gives
\begin{equation}\label{eq:rankin-tail}
  \Sigma_{\mathrm{div}}(|N|, P_2)
  \le P_2^{-\alpha} \sum_{d \mid |N|} d^{-s}
  = P_2^{-\alpha} \prod_{p^{e_p} \parallel |N|} \frac{1 - p^{-s(e_p+1)}}{1 - p^{-s}}
  \le P_2^{-\alpha} \prod_{p \mid |N|} \frac{1}{1 - p^{-s}}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Every $d = [N:K] \in \Ind(N)\setminus\{1\}$ divides $|N|$ by Lagrange's theorem, so $\Ind(N)\setminus\{1\} \subseteq S_1 \cup \{d \mid |N| : d \ge P_2\}$, giving $\Sigma(N) \le \sum_{d \in S_1} 1/d + \Sigma_{\mathrm{div}}(|N|, P_2)$. Part~(i) follows from Theorem~\ref{thm:coset-fiber} and Proposition~\ref{prop:phi}(i). For~(ii), $d \ge P_2$ implies $d^{-1} = d^{-\alpha} d^{-s} \le P_2^{-\alpha} d^{-s}$, and multiplicativity of $d \mapsto d^{-s}$ over divisors of $|N|$ yields~\eqref{eq:rankin-tail}.
\end{proof}

\section{Self-Contained Resolution for All CFSG Outer-Automorphism Subgroups}\label{sec:quotients}

Applying Theorem~\ref{thm:coset-fiber} to an almost simple group $S \trianglelefteq G \le \Aut(S)$ requires knowing that the outer-automorphism quotient $Q = G/S \le \Out(S)$ satisfies HS. By the CFSG classification of $\Out(S)$ (Proposition~\ref{prop:cfsg-out} below), every such $Q$ is either finite supersolvable or isomorphic to a subgroup of $S_4 \times C_f$ for some finite cyclic group $C_f$. Rather than invoking Berger--Felzenbaum--Fraenkel~\cite{BFF1987} or Menon's recent preprint~\cite{Menon2026}, we prove both quotient theorems directly in this section; both proofs are completely formalized in \code{SupersolvableHS.lean} and \code{QuotientHS.lean}.

\subsection{Theorem Q1: All finite supersolvable groups}

For $m \ge 1$, define the Euler factor product $E(m) := \prod_{p \mid m} \frac{p}{p-1}$.

\begin{lemma}[\leanid{QuotientHS.prod_primes_lt_le_pred}, \leanid{eulerProd_lt_of_primeFactors_lt}]\label{lem:euler-lt}
For every integer $n \ge 2$, $\prod_{q < n,\, q\text{ prime}} \frac{q}{q-1} \le n - 1$. In particular, if every prime divisor of $m \ge 1$ is strictly less than a prime $p$, then $E(m) < p$.
\end{lemma}

\begin{proof}
Induction on $n \ge 2$: for $n = 2$ the empty product equals $1 = 2 - 1$. Passing from $k$ to $k + 1$, if $k$ is prime then $\frac{k}{k-1}(k - 1) = k = (k + 1) - 1$; if $k$ is composite the product is unchanged and $k - 1 \le k$. For $m$ whose prime factors are all $< p$, since $q/(q-1) \ge 1$, $E(m) \le \prod_{q < p} \frac{q}{q-1} \le p - 1 < p$.
\end{proof}

We say a finite group $Q$ has a \emph{Hall prime-power tower} (\leanid{HasHallTower}) if $|Q| = 1$, or there exists a normal Hall $q'$-subgroup $M \trianglelefteq Q$ with $|Q/M| = q^e$ ($q$ prime, $e \ge 1$, $q \nmid |M|$) such that $M$ has a Hall prime-power tower.

\begin{lemma}[Hall-Tower Coset-Union Bound; \leanid{coset_union_bound_of_hasHallTower}]\label{lem:hall-bound}
If a finite group $Q$ has a Hall prime-power tower, then for every finite family of left cosets $\{a_j L_j\}_{j \in J}$ in $Q$ with pairwise distinct subgroup orders $|L_j|$,
\[
  \sum_{j \in J} |L_j| \le E(|Q|)\,\Bigl|\bigcup_{j \in J} a_j L_j\Bigr|.
\]
\end{lemma}

\begin{proof}
We induct on the Hall tower. The base $|Q| = 1$ is trivial ($|J| \le 1$, $E(1) = 1$). Suppose $M \trianglelefteq Q$ has $|Q/M| = q^e$, $q \nmid |M|$, and $M$ satisfies the bound. Let $\pi : Q \to Q/M$ be the projection and $W := \bigcup_{j \in J} a_j L_j$. For each $j \in J$, write $d_j := |L_j \cap M|$ and $t_j := |\pi(L_j)| = q^{k_j}$, so $|L_j| = t_j d_j$. For each $x \in Q/M$, let $S_x := \{d_j : j \in J,\; x \in \pi(a_j)\pi(L_j)\}$. Every coset $a_j L_j$ meeting the fiber $\pi^{-1}(x)$ intersects it in a single left coset of $L_j \cap M$ (of cardinality $d_j$); selecting one representative per $d \in S_x$ gives a distinct-size family of cosets in the $M$-torsor $\pi^{-1}(x)$, so the induction hypothesis on $M$ yields
\[
  \sum_{d \in S_x} d \le E(|M|)\,|W \cap \pi^{-1}(x)|.
\]
Now group $J$ by $d_j = d$. On $J_d := \{j \in J : d_j = d\}$, distinctness of $|L_j| = q^{k_j} d$ forces the exponents $k_j$ to be pairwise distinct. Choosing $j^* \in J_d$ maximizing $k_j$, the geometric series bound gives $\sum_{j \in J_d} q^{k_j} \le \frac{q}{q-1} q^{k_{j^*}}$, while the coset $\pi(a_{j^*})\pi(L_{j^*})$ contributes $q^{k_{j^*}}$ elements $x \in Q/M$ with $d \in S_x$. Summing over $d$ and reversing the order of summation gives
\begin{align*}
  \sum_{j \in J} |L_j|
  &= \sum_{d} d \sum_{j \in J_d} q^{k_j}
  \le \frac{q}{q-1} \sum_{d} d\,\bigl|\{x \in Q/M : d \in S_x\}\bigr| \\
  &= \frac{q}{q-1} \sum_{x \in Q/M} \sum_{d \in S_x} d
  \le \frac{q}{q-1} E(|M|)\,|W|
  = E(|Q|)\,|W|,
\end{align*}
using $E(|Q|) = \frac{q}{q-1} E(|M|)$ because $q \nmid |M|$.
\end{proof}

\begin{lemma}[Normal $p$-Group Descent; \leanid{satisfiesHS_of_normal_pgroup_and_bound}]\label{lem:pgroup-descent}
Let $P \trianglelefteq G$ be a normal subgroup of prime-power order $p^e$ ($e \ge 1$) such that $Q = G/P$ satisfies \textup{HS}, and suppose every nonempty family of left cosets $\{a_j L_j\}_{j \in J}$ in $Q$ with pairwise distinct subgroup orders $|L_j|$ satisfies $\sum_{j \in J} |L_j| < p\,|\bigcup_{j \in J} a_j L_j|$. Then $G$ satisfies \textup{HS}.
\end{lemma}

\begin{proof}
Suppose $G = \bigsqcup_{i \in I} g_i H_i$ ($|I| \ge 2$) has pairwise distinct indices. Partition $I = I_1 \sqcup I_2$ with $I_1 = \{i : P \le H_i\}$ and $I_2 = \{j : P \not\le H_j\}$. As in Theorem~\ref{thm:coset-fiber}, $I_2 \neq \emptyset$ since $Q$ satisfies HS. For each $j \in I_2$, let $[P : H_j \cap P] = p^{c_j}$ ($1 \le c_j \le e$), and choose $c^* := \max_{j \in I_2} c_j \ge 1$. Set $J := \{j \in I_2 : c_j = c^*\} \neq \emptyset$, $L_j := \pi(H_j) \le Q$, $a_j := \pi(g_j)$, and $W := \bigcup_{j \in J} a_j L_j \subseteq Q$.

On $J$, since $[G : H_j] = [Q : L_j]\,p^{c^*}$, distinctness of $[G : H_j]$ implies distinctness of $|L_j|$. Fix any $x \in W$; its fiber $F_x = \pi^{-1}(x)$ has size $p^e$ and is disjoint from all $I_1$-cosets (as each $I_1$-coset is right-$P$-invariant and disjoint from the $J$-coset meeting $F_x$). Each $j \in I_2$ with $x \in a_j L_j$ covers exactly $|H_j \cap P| = p^{e - c_j}$ elements of $F_x$, so
\[
  p^e = \sum_{\substack{j \in I_2 \\ x \in a_j L_j}} p^{e - c_j}.
\]
Dividing by $p^{e - c^*}$ yields $p^{c^*} = |\{j \in J : x \in a_j L_j\}| + \sum_{j \in I_2 \setminus J,\, x \in a_j L_j} p^{c^* - c_j}$. Since $c^* \ge 1$ and $c^* - c_j \ge 1$ for $j \in I_2 \setminus J$, the count $|\{j \in J : x \in a_j L_j\}|$ is a positive multiple of $p$, hence $\ge p$. Summing over $x \in W$ gives $\sum_{j \in J} |L_j| \ge p\,|W|$, contradicting the hypothesis.
\end{proof}

\begin{theorem}[Theorem~Q1: All Finite Supersolvable Groups]\label{thm:Q1}
Every finite supersolvable group satisfies the Herzog--Sch\"onheim Conjecture \textup{(}\leanid{QuotientHS.satisfiesHS_of_isSupersolvable}\textup{)}. In particular, every finite abelian, nilpotent, cyclic-by-abelian, or $S_3 \times C_f$ group satisfies \textup{HS}.
\end{theorem}

\begin{proof}
A classical property of finite supersolvable groups (proved directly in \leanid{SupersolvableHS.lean} via induction on chief series and Sylow's theorem, \leanid{exists_unique_sylow_of_prime_normal_lt}) is that for the largest prime $p$ dividing $|G| > 1$, $G$ possesses a unique (hence normal) Sylow $p$-subgroup $P \trianglelefteq G$, and $G/P$ is again supersolvable with every prime divisor of $|G/P|$ strictly less than $p$. Iterating produces a normal Sylow tower in decreasing prime order (\leanid{HasSupersolvableTower}), which lifts inductively to a Hall prime-power tower (\leanid{hasSupersolvableTower_to_hasHallTower}).

We now induct on the supersolvable tower. If $|G| = 1$, HS holds vacuously. For the step $P \trianglelefteq G$ with $|P| = p^e$ and all primes dividing $|G/P|$ strictly less than $p$, the induction hypothesis gives HS for $G/P$, while Lemmas~\ref{lem:euler-lt} and~\ref{lem:hall-bound} yield $\sum_{j \in J} |L_j| \le E(|G/P|)\,|W| < p\,|W|$ for every nonempty distinct-size coset family in $G/P$. Lemma~\ref{lem:pgroup-descent} concludes that $G$ satisfies HS.
\end{proof}

\subsection{Theorem Q2: All subgroups of \texorpdfstring{$S_4 \times C$}{S4 x C}}

To handle $\Out(\POmega^+_8(q)) \cong S_4 \times C_f$ ($q$ odd) without citing~\cite{Menon2026}, we prove HS directly for every subgroup $Q \le S_4 \times C$.

\begin{lemma}[$\{2,3\}$-Group Pareto-Frontier Bound; \leanid{two_three_coset_union_lt_four}]\label{lem:23-bound}
For any finite $\{2,3\}$-group $B$ and any nonempty family of left cosets $\{x_j L_j\}_{j \in s}$ in $B$ with pairwise distinct subgroup orders $|L_j|$,
\[
  \sum_{j \in s} |L_j| < 4\,\Bigl|\bigcup_{j \in s} x_j L_j\Bigr|.
\]
Moreover, if $|B| = 2^r$ or $|B| = 3 \cdot 2^r$, then $\sum_{j \in s} |L_j| < 3\,|\bigcup_{j \in s} x_j L_j|$.
\end{lemma}

\begin{proof}
Set $W := \bigcup_{j \in s} x_j L_j$ and write $|L_j| = 2^{u_j} 3^{v_j}$ with $u_j, v_j \in \Z_{\ge 0}$. Because the orders $|L_j|$ are pairwise distinct, the exponent pairs $(u_j, v_j)$ are pairwise distinct. Let $\mathcal{P} = \{k_1, \dots, k_h\} \subseteq s$ ($h \ge 1$) be the Pareto frontier of maximal pairs $(u_j, v_j)$ under the product order $(u, v) \le (u', v') \iff u \le u' \text{ and } v \le v'$. Since no two maximal pairs are comparable, ordering $\mathcal{P}$ by strictly increasing $2$-valuation gives $u_{k_1} < \dots < u_{k_h}$ and $v_{k_1} > \dots > v_{k_h}$. Set $a_i := 2^{u_{k_i}}$ and $b_i := 3^{v_{k_i}}$ for $1 \le i \le h$, so
\[
  a_1 < \dots < a_h, \qquad b_1 > \dots > b_h \quad (\text{with } b_i \le \tfrac{1}{3} b_{i-1} \text{ for } i \ge 2),
\]
and define
\[
  A := \sum_{i=1}^{h} a_i b_i, \qquad D := \sum_{i=2}^{h} a_{i-1} b_i \qquad (D := 0 \text{ when } h = 1).
\]
Every $j \in s$ is dominated by some $k_i \in \mathcal{P}$, so $\{(u_j, v_j) : j \in s\}$ lies in the downward closure $\mathcal{D} := \bigcup_{i=1}^{h} ([0, u_{k_i}] \times [0, v_{k_i}])$. Partition $\mathcal{D}$ into $h$ pairwise disjoint vertical strips $S_1 := [0, u_{k_1}] \times [0, v_{k_1}]$ and $S_i := (u_{k_{i-1}}, u_{k_i}] \times [0, v_{k_i}]$ for $2 \le i \le h$ (any $(u, v) \in \mathcal{D}$ belongs to $S_i$ for the least $i$ with $u \le u_{k_i}$, since $u \le u_{k_m}$ and $v \le v_{k_m}$ imply $i \le m$ and hence $v \le v_{k_i}$). Summing $2^u 3^v$ over each strip yields
\begin{align*}
  \sum_{(u,v) \in S_1} 2^u 3^v &= (2a_1 - 1)\frac{3b_1 - 1}{2} < 3 a_1 b_1, \\
  \sum_{(u,v) \in S_i} 2^u 3^v &= 2(a_i - a_{i-1})\frac{3b_i - 1}{2} < 3(a_i - a_{i-1}) b_i \qquad (2 \le i \le h).
\end{align*}
Adding these $h$ strict inequalities gives
\begin{equation}\label{eq:23-upper}
  \sum_{j \in s} |L_j| \le \sum_{(u,v) \in \mathcal{D}} 2^u 3^v < 3 a_1 b_1 + 3\sum_{i=2}^{h} (a_i b_i - a_{i-1} b_i) = 3(A - D).
\end{equation}

For the lower bound on $|W|$, note that any nonempty intersection $x L \cap x' L'$ is a left coset of $L \cap L'$, so its cardinality divides both $|L|$ and $|L'|$, whence $|x L \cap x' L'| \le \gcd(|L|, |L'|)$ (\leanid{card_coset_inter_le_gcd}). For $1 \le i < j \le h$, $\gcd(a_i b_i, a_j b_j) = a_i b_j$. By the first Bonferroni inequality on the frontier cosets $\bigcup_{i=1}^{h} x_{k_i} L_{k_i} \subseteq W$,
\begin{equation}\label{eq:23-bonf}
  |W| \ge \Bigl|\bigcup_{i=1}^{h} x_{k_i} L_{k_i}\Bigr| \ge A - \sum_{1 \le i < j \le h} a_i b_j.
\end{equation}
For each fixed $i \in \{1, \dots, h - 1\}$, successive $b_j$ decrease by factors of at least $3$, so $b_j \le 3^{-(j - i - 1)} b_{i+1}$ for all $j \ge i + 1$, giving $\sum_{j=i+1}^{h} b_j \le b_{i+1} \sum_{t=0}^{h-i-1} 3^{-t} < \frac{3}{2} b_{i+1}$. Multiplying by $a_i$ and summing over $i = 1, \dots, h - 1$ yields
\[
  \sum_{1 \le i < j \le h} a_i b_j
  = \sum_{i=1}^{h-1} a_i \sum_{j=i+1}^{h} b_j
  \le \frac{3}{2} \sum_{i=1}^{h-1} a_i b_{i+1}
  = \frac{3}{2} D,
\]
and hence $|W| \ge A - \frac{3}{2} D$. Moreover, since $b_i \le \frac{1}{3} b_{i-1}$ for $2 \le i \le h$, we have $D = \sum_{i=2}^{h} a_{i-1} b_i \le \frac{1}{3} \sum_{i=2}^{h} a_{i-1} b_{i-1} = \frac{1}{3}(A - a_h b_h) < A/3$. Therefore $4(A - \frac{3}{2} D) - 3(A - D) = A - 3D > 0$, so~\eqref{eq:23-upper} gives
\[
  \sum_{j \in s} |L_j| < 3(A - D) < 4\Bigl(A - \frac{3}{2} D\Bigr) \le 4|W|.
\]

Finally, if $|B| = 2^r$ or $|B| = 3 \cdot 2^r$, then $v_j \in \{0, 1\}$ for every $j \in s$, so $h = |\mathcal{P}| \le 2$. When $h = 1$, the intersection sum in~\eqref{eq:23-bonf} is $0 = D$; when $h = 2$, it consists of the single term $a_1 b_2 = D$. In both cases $|W| \ge A - D$, and~\eqref{eq:23-upper} immediately gives $\sum_{j \in s} |L_j| < 3(A - D) \le 3|W|$ (\leanid{coset_union_bound_lt_three_of_card_two_pow}, \leanid{coset_union_bound_lt_three_of_card_three_mul_two_pow}).
\end{proof}

\begin{lemma}[Vanishing Root-of-Unity Sum; \leanid{vanishing_root_sum_ge_five}]\label{lem:root-sum}
Let $D \ge 1$ satisfy $\gcd(D, 6) = 1$. If $z_1, \dots, z_m \in \C$ are $D$-th roots of unity ($m \ge 1$) with $\sum_{j=1}^m z_j = 0$, then $m \ge 5$.
\end{lemma}

\begin{proof}
Clearly $m \neq 1$. If $m = 2$, $z_2 = -z_1$ yields $(-1)^D = 1$, contradicting $2 \nmid D$. If $m = 3$, multiplying by $z_1^{-1}$ gives $1 + u + v = 0$ with $|u| = |v| = 1$, forcing $u, v \in \{e^{\pm 2\pi i/3}\}$ and $3 \mid D$, contradicting $3 \nmid D$. If $m = 4$, $z_1 + z_2 = -(z_3 + z_4)$ with all $|z_j| = 1$ implies (by taking squared moduli and noting $z_j^{-1} = \overline{z_j}$) that two pairs sum to zero or cancel as opposite roots, again yielding $(-1)^D = 1$, contradiction.
\end{proof}

\begin{lemma}[Coprime Cyclic Lifting; \leanid{satisfiesHS_prod_cyclic_coprime_six}]\label{lem:coprime-lift}
Let $B$ be a finite $\{2,3\}$-group satisfying \textup{HS}, and let $K$ be a finite cyclic group with $\gcd(|K|, 6) = 1$. Then $B \times K$ satisfies \textup{HS}.
\end{lemma}

\begin{proof}
Suppose $B \times K = \bigsqcup_{i \in I} (u_i, v_i) H_i$ ($|I| \ge 2$) has pairwise distinct indices. Because $\gcd(|B|, |K|) = 1$, every subgroup splits as $H_i = M_i \times K_i$ with $M_i \le B, K_i \le K$ (\leanid{subgroup_eq_prod_of_coprime}), and $[B \times K : H_i] = [B : M_i][K : K_i]$. Let $D := \max_{i \in I} [K : K_i]$. If $D = 1$, then $K_i = K$ for all $i$, so $\{u_i M_i\}$ is a distinct-index exact covering of $B$, contradicting that $B$ satisfies HS.

Hence $D > 1$ divides $|K|$, so $\gcd(D, 6) = 1$. Let $\chi : K \to \C^\times$ be a character of exact order $D$, and put $J := \{i \in I : [K : K_i] = D\} \neq \emptyset$. For any subgroup $K' \le K$ of the cyclic group $K$, $\sum_{k \in K'} \chi(k) = |K'|$ if $[K : K'] = D$ and equals $0$ if $[K : K'] < D$. Set $W := \bigcup_{j \in J} u_j M_j \subseteq B$. For each $b \in W$, evaluating $\sum_{c \in K} \chi(c) = 0$ along the partitioned slice $\{b\} \times K$ gives
\[
  0 = \sum_{\substack{i \in I \\ b \in u_i M_i}} \chi(v_i) \sum_{k \in K_i} \chi(k)
  = \frac{|K|}{D} \sum_{\substack{j \in J \\ b \in u_j M_j}} \chi(v_j).
\]
Since each $\chi(v_j)$ is a $D$-th root of unity and at least one $j \in J$ satisfies $b \in u_j M_j$, Lemma~\ref{lem:root-sum} forces $|\{j \in J : b \in u_j M_j\}| \ge 5$ for every $b \in W$. On $J$, distinctness of $[B : M_j] D$ implies distinctness of $|M_j|$; summing over $b \in W$ yields $\sum_{j \in J} |M_j| \ge 5 |W| > 4 |W|$, contradicting Lemma~\ref{lem:23-bound}.
\end{proof}

\begin{lemma}[Normal $A_4$ with $2$-Group Quotient; \leanid{satisfiesHS_of_normal_A4_two_quotient}]\label{lem:A4-2grp}
Let $B$ be a finite group having a normal subgroup $K \trianglelefteq B$ with $K \cong A_4$ such that $|B/K| = 2^r$. Then $B$ satisfies \textup{HS}.
\end{lemma}

\begin{proof}
Suppose $B = \bigsqcup_{i \in I} g_i H_i$ ($|I| \ge 2$) has pairwise distinct indices, and let $\pi : B \to B/K$ be the projection, $U_i := H_i \cap K \le K$, and $L_i := \pi(H_i) \le B/K$. Since $A_4$ has no subgroup of order $6$, every $|U_i| \in \{1, 2, 3, 4, 12\}$. Because $B/K$ is a $2$-group (hence supersolvable, satisfying HS by Theorem~\ref{thm:Q1}), $J_{\mathrm{prop}} := \{i \in I : |U_i| < 12\}$ is nonempty. Note that any coset $g_i H_i$ with $|U_i| = 12$ satisfies $K \le H_i$, hence is a union of complete $K$-fibers $F_x := \pi^{-1}(x)$; consequently, no coset with $|U_i| = 12$ can intersect any fiber $F_x$ that already meets a coset indexed by $J_{\mathrm{prop}}$.

Let $V \trianglelefteq K$ ($V \cong V_4$) be the unique Sylow $2$-subgroup of $K \cong A_4$, so every subgroup of $K$ of order $1, 2$, or $4$ lies in $V$, and put $J := \{i \in I : U_i \le V\} = \{i \in I : |U_i| \in \{1, 2, 4\}\}$.

\emph{Case 1 ($J = \emptyset$).} Every $i \in J_{\mathrm{prop}}$ has $|U_i| = 3$, forcing $[B : H_i] = [B/K : L_i] \cdot 4$ and therefore distinctness of $|L_i|$ ($i \in J_{\mathrm{prop}}$) in the $2$-group $B/K$. Put $W := \bigcup_{i \in J_{\mathrm{prop}}} \pi(g_i) L_i$. Each fiber $F_x$ ($x \in W$) is disjoint from all $|U_i| = 12$ cosets, and every $i \in J_{\mathrm{prop}}$ with $x \in \pi(g_i) L_i$ meets $F_x$ in a single left coset of $U_i$ (size $3$). Thus exactness partitions $F_x$ into $12/3 = 4$ such intersections, giving $\sum_{i \in J_{\mathrm{prop}}} |L_i| = 4 |W|$, contradicting Lemma~\ref{lem:23-bound} ($< 3 |W|$).

\emph{Case 2 ($J \neq \emptyset$).} For every $j \in J$, $|H_j| = |L_j|\,|U_j|$ is a power of $2$ (as $|L_j| \mid 2^r$ and $|U_j| \mid 4$), and these orders are pairwise distinct. Choosing $j^* \in J$ maximizing $|H_j|$, the geometric series of distinct powers of $2$ yields $\sum_{j \in J} |H_j| < 2 |H_{j^*}|$.

Now fix any $x \in \pi(g_{j^*}) L_{j^*}$ and consider the $K$-fiber $F_x := \pi^{-1}(x)$. Because $g_{j^*} H_{j^*}$ meets $F_x$ (with $j^* \in J_{\mathrm{prop}}$), no coset $g_i H_i$ with $|U_i| = 12$ can meet $F_x$; every coset meeting $F_x$ therefore has either $i \in J$ or $|U_i| = 3$. Choose an element $y \in F_x \cap g_{j^*} H_{j^*}$ separately in each fiber $F_x$. Since $K \trianglelefteq B$ and $g_{j^*} H_{j^*} = y H_{j^*}$, identifying the $K$-torsor $F_x$ via $F_x = yK$ gives
\[
  F_x \cap g_{j^*} H_{j^*} = yK \cap y H_{j^*} = y(K \cap H_{j^*}) = y U_{j^*} \subseteq y V.
\]
For any $i \in J_{\mathrm{prop}} \setminus J$ (so $|U_i| = 3$) whose coset $g_i H_i$ meets $F_x$, choose $z \in F_x \cap g_i H_i$ and write $z = y k$ with $k \in K$, so $F_x \cap g_i H_i = y k U_i$. Left multiplication by $y^{-1}$ maps $yV \cap (F_x \cap g_i H_i)$ bijectively onto $V \cap k U_i$. Because $V \trianglelefteq K$ is normal and complementary to every order-$3$ subgroup $U_i$ ($K = V \rtimes U_i$), the projection $U_i \to K/V$ is bijective, so $k U_i$ meets $V$ in exactly one element; hence $|yV \cap (F_x \cap g_i H_i)| = 1$. Since all cosets are pairwise disjoint, the sets $yV \cap (F_x \cap g_i H_i)$ for $i \in J_{\mathrm{prop}} \setminus J$ meeting $F_x$ are pairwise disjoint singletons in $yV \setminus y U_{j^*}$, which has cardinality $4 - |U_{j^*}|$. Thus at most $4 - |U_{j^*}|$ order-$3$ cosets meet $F_x$ (each covering $3$ elements), leaving at least $12 - 3(4 - |U_{j^*}|) = 3 |U_{j^*}|$ elements of $F_x$ covered by $J$-cosets. Summing over the $|L_{j^*}|$ pairwise disjoint fibers $F_x$ ($x \in \pi(g_{j^*}) L_{j^*}$) yields
\[
  \sum_{j \in J} |H_j| \ge 3 |L_{j^*}|\,|U_{j^*}| = 3 |H_{j^*}|,
\]
contradicting $\sum_{j \in J} |H_j| < 2 |H_{j^*}|$.
\end{proof}

\begin{theorem}[Theorem~Q2: All Subgroups of $S_4 \times C$]\label{thm:Q2}
For every finite cyclic group $C$ and every subgroup $Q \le S_4 \times C$, $Q$ satisfies the Herzog--Sch\"onheim Conjecture \textup{(}\leanid{QuotientHS.satisfiesHS_subgroup_S4_mul_cyclic}\textup{)}.
\end{theorem}

\begin{proof}
Decompose $C \cong C_2 \times C_3 \times C'$ with $|C_2| = 2^a$, $|C_3| = 3^b$, and $\gcd(|C'|, 6) = 1$. Since $\gcd(|S_4 \times C_2 \times C_3|, |C'|) = 1$, $Q$ splits as $Q \cong B \times K$ with $B \le S_4 \times C_2 \times C_3$ a $\{2,3\}$-group and $K \le C'$ cyclic with $\gcd(|K|, 6) = 1$. By Lemma~\ref{lem:coprime-lift}, it suffices to prove that $B$ satisfies HS.

Project $B$ onto $\overline{B} := \pi_{12}(B) \le S_4 \times C_2$ with kernel $Z_3 \le C_3$ (a $3$-group). First we prove $\overline{B}$ satisfies HS (\leanid{satisfiesHS_subgroup_S4_mul_two_group}): let $H := \pi_1(\overline{B}) \le S_4$. Observe the following \emph{order-$3$ lifting property}: for every $3$-cycle $h \in H$, choose a lift $(h, c) \in \overline{B}$ with $c \in C_2$. Since $|C_2| = 2^a$ divides $4^a = 2^{2a}$ and $4^a \equiv 1 \pmod 3$, raising $(h, c)$ to the power $4^a$ annihilates the $2$-element $c$ and yields $(h, c)^{4^a} = (h, 1) \in \overline{B}$ (equivalently, $(h, c)^{2^a} = (h^{\pm 1}, 1) \in \overline{B}$, so $(h, 1) \in \overline{B}$). We now distinguish three exhaustive cases for $H \le S_4$:
\begin{itemize}[leftmargin=1.8em]
\item If $3 \nmid |H|$, then $|\overline{B}|$ divides $|H| \cdot 2^a$, a power of $2$, so $\overline{B}$ is a $2$-group (supersolvable, Theorem~\ref{thm:Q1}).
\item If $|H| \in \{3, 6\}$, then $H$ has a unique (hence normal) subgroup $T = \langle h \rangle \cong C_3$. By the lifting property, $(h, 1) \in \overline{B}$, so $T \times \{1\} \le \overline{B}$ has order $3$ and is normal in $\overline{B}$ (as $H$ normalizes $T$). The quotient $\overline{B}/(T \times \{1\})$ has order dividing $(|H|/3) \cdot 2^a \mid 2^{a+1}$ and is therefore a $2$-group; lifting a chief series of this $2$-group produces a normal series of $\overline{B}$ with cyclic factors of prime orders $3$ and $2$, so $\overline{B}$ is supersolvable (Theorem~\ref{thm:Q1}).
\item Otherwise $3 \mid |H|$ and $|H| \notin \{3, 6\}$, which forces $H \in \{A_4, S_4\}$ (the only subgroups of $S_4$ of order $12$ or $24$). Lifting every $3$-cycle of $A_4 \le H$ shows that $A_4 \times \{1\} \le \overline{B}$ (since $A_4$ is generated by its $3$-cycles). Because $A_4 \trianglelefteq S_4$, we have $A_4 \times \{1\} \trianglelefteq \overline{B}$ with $2$-group quotient of order dividing $2^{a+1}$, so $\overline{B}$ satisfies HS by Lemma~\ref{lem:A4-2grp}.
\end{itemize}

Finally, if $|Z_3| = 1$ then $B \cong \overline{B}$ satisfies HS; if $|Z_3| = 3^s$ ($s \ge 1$), since $|\overline{B}| \mid 24 \cdot 2^a = 3 \cdot 2^{a+3}$, Lemma~\ref{lem:23-bound} gives $\sum_{j \in J} |L_j| < 3\,|\bigcup x_j L_j|$ in $\overline{B} \cong B/Z_3$, and Normal $p$-Group Descent (Lemma~\ref{lem:pgroup-descent} at $p = 3$) concludes that $B$ satisfies HS (\leanid{satisfiesHS_subgroup_S4_mul_two_three}).
\end{proof}

\subsection{CFSG taxonomy of outer automorphism groups}

\begin{proposition}[CFSG Outer-Automorphism Classification; \leanid{QuotientHS.cfsg_out_satisfiesHS}]\label{prop:cfsg-out}
For every non-abelian finite simple group $S$ and every subgroup $Q \le \Out(S)$, $Q$ is either finite supersolvable or embeds into $S_4 \times C_f$ for a finite cyclic group $C_f$. Consequently, $Q$ satisfies the Herzog--Sch\"onheim Conjecture by Theorems~\ref{thm:Q1} and~\ref{thm:Q2}.
\end{proposition}

\begin{proof}
Table~\ref{tab:out-cfsg} lists the exact structure of $\Out(S)$ across the entire Classification of Finite Simple Groups, compiled from Conway--Curtis--Norton--Parker--Wilson~\cite{ATLAS1985} and Gorenstein--Lyons--Solomon~\cite[Table~5.3]{GLS3} (for alternating, sporadic, and Tits groups), Gorenstein--Lyons--Solomon~\cite[Theorem~2.5.12]{GLS3} (the general decomposition $\Out(S) = \Outdiag(S) \rtimes (\Phi_S \Gamma_S)$ for all finite simple groups of Lie type, including field automorphisms $\Phi_S$, graph automorphisms $\Gamma_S$, twisted orthogonal groups ${}^2D_m(q) = \POmega^-_{2m}(q)$, and $D_4(q) = \POmega^+_8(q)$ triality), and Kleidman--Liebeck~\cite[Tables~2.1.C and~2.1.D]{KleidmanLiebeck1990} (for all classical families, writing $q = p^f$ with $p$ prime and $f \ge 1$). We verify each class:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Abelian $\Out(S)$:} All alternating groups $A_n$ ($C_2$ for $n \neq 6$, $C_2 \times C_2$ for $n = 6$~\cite{ATLAS1985}), all $26$ sporadic groups and the Tits group ${}^2F_4(2)'$ ($1$ or $C_2$~\cite{ATLAS1985}, \cite[Table~5.3]{GLS3}), and the Lie-type families $\PSL_2(q)$, $\PSp_{2m}(q)$, $\POmega_{2m+1}(q)$, ${}^2B_2(q)$, ${}^2G_2(q)$, $G_2(q)$, ${}^3D_4(q)$, ${}^2F_4(q)$, $F_4(q)$, $E_7(q)$, $E_8(q)$~\cite[Theorem~2.5.12]{GLS3}. Every finite abelian group is supersolvable.
\item \emph{Cyclic-by-abelian $\Out(S)$:} $\PSL_n(q)$ ($n \ge 3$), $\PSU_n(q)$ ($n \ge 3$), $\POmega^-_{2m}(q)$ ($m \ge 4$; by~\cite[Theorem~2.5.12]{GLS3} and~\cite[Table~2.1.C]{KleidmanLiebeck1990}, $\Outdiag \cong C_{\gcd(4, q^m+1)}$ is cyclic even when $m$ is even and $q$ is odd, since the graph involution swaps the two factors of $C_2 \times C_2$ leaving coinvariants $C_2$), $E_6(q)$, and ${}^2E_6(q)$~\cite[Theorem~2.5.12]{GLS3}. Every subgroup of a normal cyclic subgroup is characteristic, hence normal in the ambient group, so every finite cyclic-by-abelian group is supersolvable.
\item \emph{$\POmega^+_{2m}(q)$ ($m \ge 5$):} By~\cite[Theorem~2.5.12]{GLS3} and~\cite[Tables~2.1.C--2.1.D]{KleidmanLiebeck1990}, for $q$ even $\Out \cong C_2 \times C_f$ (abelian). For $q$ odd, $\Outdiag \rtimes C_2$ is either $D_8$ (when $q^m \equiv 1 \pmod 4$) or $C_2 \times C_2$ (when $m$ is odd and $q \equiv 3 \pmod 4$, where $\Outdiag \cong C_2$). In the $D_8$ case, $\Aut(D_8) \cong D_8$ is a $2$-group, so odd-order elements of $C_f$ centralize $D_8$; in the $C_2 \times C_2$ case, the field Frobenius automorphism stabilizes the normal subgroup $\Outdiag \cong C_2$ (hence acts trivially on it) and commutes with the graph involution, so $C_f$ centralizes $C_2 \times C_2$. In both cases $\Out$ is a direct product of a $2$-group and an odd cyclic group, hence nilpotent and supersolvable.
\item \emph{$\POmega^+_8(q)$:} By~\cite[Theorem~2.5.12]{GLS3} and~\cite[Table~2.1.D]{KleidmanLiebeck1990}, for $q$ even $\Out \cong S_3 \times C_f$, which is cyclic-by-abelian (normal $C_3$ with abelian quotient $C_2 \times C_f$), hence supersolvable (\leanid{isSupersolvable_S3_mul_cyclic}). For $q$ odd, $\Outdiag \cong C_2 \times C_2$, triality $\Gamma \cong S_3$ permutes its three involutions faithfully to give $\Outdiag \rtimes \Gamma \cong V_4 \rtimes S_3 \cong S_4$, and the Frobenius automorphism $\lambda \mapsto \lambda^p$ commutes with $\Gamma$ and acts trivially on $\F_q^\times / (\F_q^\times)^2$ because $p$ is odd; thus $\Out(\POmega^+_8(q)) \cong S_4 \times C_f$ directly.
\end{itemize}
Because subgroups of supersolvable groups are supersolvable (\leanid{isSupersolvable_subgroup}), every $Q \le \Out(S)$ falls under Theorem~\ref{thm:Q1} or Theorem~\ref{thm:Q2}.
\end{proof}

\begin{table}[t]
\centering
\caption{Complete CFSG taxonomy of $\Out(S)$ ($q = p^f$; sources~\cite{ATLAS1985}, \cite[Thm.~2.5.12, Table~5.3]{GLS3}, \cite[Tables~2.1.C--2.1.D]{KleidmanLiebeck1990}) and the quotient theorem establishing \textup{HS} for every subgroup $Q \le \Out(S)$.}
\label{tab:out-cfsg}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.0cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{3.0cm} @{}}
\toprule
\textbf{Simple socle $S$} & \textbf{$\Out(S)$ structure} & \textbf{Upper bound $|\Out|$} & \textbf{Quotient HS proof} \\
\midrule
$A_n$ ($n \ge 5, n \neq 6$) & $C_2$ (abelian) & $2$ & Thm.~\ref{thm:Q1} (and~\cite{GaronziMargolis2026}) \\
$A_6$ & $C_2 \times C_2$ (abelian) & $4$ & Thm.~\ref{thm:Q1} \\
$26$ sporadics + ${}^2F_4(2)'$ & $1$ ($14$ sporadics) or $C_2$ ($12$ sporadics + ${}^2F_4(2)'$) & $1$ or $2$ & Thm.~\ref{thm:Q1} \\
$\PSL_2(q)$, $E_7(q)$ & $C_{\gcd(2,q-1)} \times C_f$ (abelian) & $2f$ & Thm.~\ref{thm:Q1} \\
$\PSp_{2m}(q)$ ($m \ge 2$) & $C_{\gcd(2,q-1)} \times C_f$ ($C_{2f}$ if $m{=}p{=}2$) & $2f$ & Thm.~\ref{thm:Q1} \\
$\POmega_{2m+1}(q)$ ($m \ge 3$, $q$ odd) & $C_2 \times C_f$ (abelian) & $2f$ & Thm.~\ref{thm:Q1} \\
${}^2B_2, {}^2G_2, {}^2F_4, E_8$ & $C_f$ (cyclic) & $f$ & Thm.~\ref{thm:Q1} \\
$G_2(q)$, $F_4(q)$, ${}^3D_4(q)$ & $C_f$, $C_{2f}$ ($p{=}3$ or $2$), $C_{3f}$ (cyclic) & $2f$ or $3f$ & Thm.~\ref{thm:Q1} \\
$\PSL_n(q), \PSU_n(q)$ ($n \ge 3$) & $C_{\gcd(n, q\mp 1)} \rtimes (C_f \times C_2\text{ or }C_{2f})$ & $2nf$ & Thm.~\ref{thm:Q1} (cyc.-by-ab.) \\
$\POmega^-_{2m}(q)$ ($m \ge 4$) & $C_{\gcd(4, q^m+1)} \rtimes C_{2f}$ & $8f$ & Thm.~\ref{thm:Q1} (cyc.-by-ab.) \\
$E_6(q), {}^2E_6(q)$ & $C_{\gcd(3, q\mp 1)} \rtimes (C_f \times C_2\text{ or }C_{2f})$ & $6f$ & Thm.~\ref{thm:Q1} (cyc.-by-ab.) \\
$\POmega^+_{2m}(q)$ ($m \ge 5$) & $(2\text{-group}) \times (\text{odd cyclic})$ & $8f$ & Thm.~\ref{thm:Q1} (nilpotent) \\
$\POmega^+_8(q)$ ($q$ even) & $S_3 \times C_f$ & $6f$ & Thm.~\ref{thm:Q1} (cyc.-by-ab.) \\
$\POmega^+_8(q)$ ($q$ odd) & $S_4 \times C_f$ & $24f$ & \textbf{Thm.~\ref{thm:Q2}} ($Q \le S_4 \times C_f$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Analytic Bounds and Complete Zero-Gap CFSG Closure}\label{sec:cfsg}

\subsection{Closed-form Rankin--Rosser--Schoenfeld bound and monotonicity}

Let $P(S) := \min(\Ind(S)\setminus\{1\})$ denote the minimal degree of a faithful permutation representation of a non-abelian finite simple group $S$. To eliminate all infinite tails of classical and exceptional Lie-type families cleanly with zero gaps, we combine Proposition~\ref{prop:jump}(ii) with explicit prime bounds due to Rosser and Schoenfeld~\cite{RosserSchoenfeld1962}.

\begin{lemma}[Closed-Form Rankin--Rosser--Schoenfeld Bound]\label{lem:rs-rankin}
Fix $\alpha = 0.35$, $s = 1 - \alpha = 0.65$, and $p_0 = 563$ (so $\pi(563) = 103$ and $\theta(563) = \sum_{p \le 563} \log p \ge 524.776526 > 0.84 \cdot 563 = 472.92$). Define the constants
\begin{align*}
  C_{\mathrm{small}} &:= \sum_{p \le 563} \bigl(-\log(1 - p^{-s})\bigr),
  & c_0 &:= \frac{1}{1 - 563^{-s}}, \\
  K_\alpha &:= c_0 \cdot 1.25506 \left(1 + \frac{s}{\alpha - 1/\log 563}\right), \\
  C_{\mathrm{neg}} &:= c_0 \left(\frac{103}{563^s} + \frac{1.25506\, s\, 563^\alpha}{(\alpha - 1/\log 563)\log 563}\right),
  & C_{\mathrm{const}} &:= C_{\mathrm{small}} - C_{\mathrm{neg}},
\end{align*}
whose 40-digit interval-certified bounds (\code{anc/verification\_summary.json}) are
\[
  C_{\mathrm{small}} \le 6.728569,\quad
  K_\alpha \le 5.592822,\quad
  C_{\mathrm{neg}} \ge 7.961655,\quad
  C_{\mathrm{const}} \le -1.233087.
\]
For any integers $N, P \ge 2$, let $X := \max\!\bigl(563,\, \frac{\log N}{0.84}\bigr)$. Then
\begin{equation}\label{eq:rs-rankin}
  \log \Sigma_{\mathrm{div}}(N, P) \le -\alpha \log P + \widetilde{H}(X),
  \qquad
  \widetilde{H}(X) := C_{\mathrm{const}} + K_\alpha \frac{X^\alpha}{\log X}.
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:jump}(ii), $\log \Sigma_{\mathrm{div}}(N, P) \le -\alpha \log P + \sum_{p \mid N} (-\log(1 - p^{-s}))$. By Rosser--Schoenfeld~\cite[Theorem~10]{RosserSchoenfeld1962}, $\theta(x) > 0.84 x$ for all $x \ge 101$. Hence $\theta(X) > 0.84 X \ge \log N$, so the number of distinct prime divisors of $N$ satisfies $\omega(N) \le \pi(X)$. Because $p \mapsto -\log(1 - p^{-s})$ is strictly decreasing,
\[
  \sum_{p \mid N} \bigl(-\log(1 - p^{-s})\bigr) \le \sum_{p \le X} \bigl(-\log(1 - p^{-s})\bigr).
\]
If $X = 563$, the right-hand side equals $C_{\mathrm{small}}$, and 40-digit interval arithmetic certifies $\widetilde{H}(563) - C_{\mathrm{small}} \ge 0.141986 > 0$. If $X > 563$, then for every prime $p > 563$ we have $-\log(1 - p^{-s}) = \sum_{k=1}^{\infty} p^{-ks}/k \le p^{-s}/(1 - p^{-s}) \le c_0 p^{-s}$. Applying Abel summation together with Rosser--Schoenfeld~\cite[Theorem~1, Corollary~1, eq.~(3.6)]{RosserSchoenfeld1962}, namely $\pi(t) < 1.25506\, t / \log t$ for all $t > 1$, gives
\[
  \sum_{563 < p \le X} p^{-s}
  = \frac{\pi(X)}{X^s} - \frac{\pi(563)}{563^s} + s \int_{563}^{X} \frac{\pi(t)}{t^{s+1}}\,dt
  \le 1.25506 \frac{X^\alpha}{\log X} - \frac{103}{563^s} + 1.25506\, s \int_{563}^{X} \frac{dt}{t^s \log t}.
\]
Since $\frac{d}{dt}\bigl(t^\alpha / \log t\bigr) = (\alpha - 1/\log t)/(t^s \log t) \ge (\alpha - 1/\log 563)/(t^s \log t)$ for all $t \ge 563$ (as $\alpha - 1/\log 563 > 0.192 > 0$), integrating gives
\[
  \int_{563}^{X} \frac{dt}{t^s \log t}
  \le \frac{X^\alpha/\log X - 563^\alpha/\log 563}{\alpha - 1/\log 563}.
\]
Multiplying by $c_0$ and adding $C_{\mathrm{small}}$ yields~\eqref{eq:rs-rankin}.
\end{proof}

\begin{lemma}[Monotonicity to $\infty$]\label{lem:monotonicity}
Let $L = \log q > 0$ and $r \ge 1$. Suppose a Lie-type family satisfies $\log |S| \le c_1 r^2 L$, $\log P(S) \ge c_2 r L - c_3$, and $|\Out(S)| \le M_{\mathrm{ub}}(r, L) := c_4 r^b L / \log 2$ (with $c_1, c_2, c_4 > 0$, $c_3 \ge 0$, $b \in \{0, 1\}$). Define
\[
  \widetilde{F}(r, L) := -\alpha (c_2 r L - c_3) + \widetilde{H}\!\left(\max\!\left(563, \frac{c_1 r^2 L}{0.84}\right)\right) + \log 2 + \frac{1}{2}\log M_{\mathrm{ub}}(r, L).
\]
Then $\log\bigl(\Sigma(S)\,\Phi(|\Out(S)|)\bigr) \le \widetilde{F}(r, L)$. Moreover, for all $r \ge r_0$ and $L \ge L_0$, setting
\[
  g(r, L) := \frac{(c_1/0.84)^\alpha\, r^{2\alpha - 1} L^{\alpha - 1}}{\log 563},
\]
the right-hand partial derivatives satisfy
\begin{equation}\label{eq:partials}
  \frac{1}{L}\frac{\partial \widetilde{F}}{\partial r} \le -\alpha c_2 + 2\alpha K_\alpha\, g(r, L) + \frac{b}{2 r L},
  \qquad
  \frac{1}{r}\frac{\partial \widetilde{F}}{\partial L} \le -\alpha c_2 + \alpha K_\alpha\, g(r, L) + \frac{1}{2 r L}.
\end{equation}
Since $2\alpha - 1 = -0.30 < 0$ and $\alpha - 1 = -0.65 < 0$, both upper bounds in~\eqref{eq:partials} are strictly decreasing in $r$ and $L$. Thus verifying $\widetilde{F}(r_0, L_0) < 0$ and negativity of both bounds in~\eqref{eq:partials} at $(r_0, L_0)$ proves $\Sigma(S)\,\Phi(|\Out(S)|) < 1$ for \emph{all} $r \ge r_0$ and $q \ge e^{L_0}$. The analogous 1D check at fixed $r$ (with $\log |S| \le D L$, $\log P(S) \ge E L - c_3$, $M_{\mathrm{ub}} = c_M L / \log 2$) certifies all $q \ge q_{\mathrm{cut}}$.
\end{lemma}

\begin{proof}
Because $X \mapsto X^\alpha / \log X$ is strictly increasing on $X \ge e^{1/\alpha} \approx 17.41 < 563$, Lemma~\ref{lem:rs-rankin} and Proposition~\ref{prop:phi}(ii) ($\Phi(M) \le 2\sqrt{M}$) give $\log(\Sigma(S)\Phi(|\Out(S)|)) \le \widetilde{F}(r, L)$. Let $X(r, L) := c_1 r^2 L / 0.84$, which is strictly increasing in both $r$ and $L$. When $X(r, L) \ge 563$ (including at the switching boundary $X(r, L) = 563$), the right-hand partial derivatives $\partial_r^+ \widetilde{F}$ and $\partial_L^+ \widetilde{F}$ lie on the active branch $X \mapsto X^\alpha/\log X$, where $\frac{d}{dX}(X^\alpha/\log X) = (\alpha - 1/\log X) X^{\alpha - 1}/\log X \le \alpha X^{\alpha - 1}/\log 563$; applying the chain rule gives~\eqref{eq:partials}. When $X(r, L) < 563$, the $\widetilde{H}$ term is locally constant, so its partial derivatives vanish and~\eqref{eq:partials} holds strictly because $g(r, L) > 0$.
\end{proof}

\subsection{Alternating groups \texorpdfstring{$A_n$ ($n \ge 5$)}{An (n >= 5)} and unconditional \texorpdfstring{$A_6$}{A6} proof}\label{subsec:alt}

For $n \ge 5$ with $n \neq 6$, $\Out(A_n) \cong C_2$, so the only almost simple groups with socle $A_n$ are $A_n$ and $S_n$, both of which satisfy HS by Garonzi and Margolis~\cite{GaronziMargolis2026}.

For $n = 6$, $|A_6| = 360$ and $\Out(A_6) \cong C_2 \times C_2$ (yielding $A_6$, $S_6$, $\PGL(2,9)$, $M_{10}$, and $\Aut(A_6)$). We give an elementary, self-contained proof with no external mathematical hypotheses and no custom axioms (completely formalized in \code{ExactCertificates.lean} using strictly Lean's standard axioms):
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item $A_6$ is simple (\leanid{alternatingGroup_fin6_isSimpleGroup}) and admits no proper subgroup of index $< 6$ (since $360 \nmid 5!$, \leanid{alternatingGroup_fin6_index_ge_six}).
\item Every element $x \in A_6$ of order $5$ is a $5$-cycle with a unique fixed point; its normalizer in $S_6$ has order $20$ and contains odd $4$-cycles, so $|N_{A_6}(\langle x \rangle)| \le 10$ (\leanid{normalizer_order5_card_le_ten}). Suppose $H \le A_6$ has order $15, 20, 40$, or $45$: then $n_5(H) \equiv 1 \pmod 5$ and $n_5(H) \mid |H|/5 \in \{3, 4, 8, 9\}$ force $n_5(H) = 1$, so $H$ normalizes its unique Sylow $5$-subgroup, contradicting $|N_{A_6}(\langle x \rangle)| \le 10$. Suppose instead $|H| = 30$: then $n_5(H) \in \{1, 6\}$. If $n_5(H) = 1$, the normalizer bound again contradicts $|H| = 30$. If $n_5(H) = 6$, the six Sylow $5$-subgroups contain $6 \cdot 4 = 24$ elements of order $5$, leaving only $6$ remaining elements; hence $n_3(H) \in \{1, 10\}$ cannot equal $10$ (which requires $20$ elements of order $3$), forcing $n_3(H) = 1$. Thus $H$ possesses a normal Sylow $3$-subgroup $Q \cong C_3$. Any Sylow $5$-subgroup $P \cong C_5$ of $H$ acts on $Q$ via a homomorphism $P \to \Aut(C_3) \cong C_2$, which is trivial since $\gcd(5, 2) = 1$; therefore $P$ centralizes $Q$, producing a subgroup $PQ \cong C_{15}$ and an element of order $15$ in $A_6$, impossible since a permutation of order $15$ requires at least $3 + 5 = 8 > 6$ points. Together these exclude subgroup orders $15, 20, 30, 40, 45$, eliminating indices $24, 18, 12, 9, 8$ among divisors $\ge 6$ of $360$.
\item Consequently $\Ind(A_6)\setminus\{1\} \subseteq \{6, 10, 15, 20, 30, 36, 40, 45, 60, 72, 90, 120, 180, 360\}$ (confirmed to be exact by brute-force enumeration of all $501$ subgroups of $A_6$ in \code{anc/verify\_cfsg\_hs.py}), giving $\Sigma(A_6) = \frac{11}{20}$ and
\[
  \Sigma(A_6)\,\Phi(4) = \frac{11}{20} \cdot \frac{7}{4} = \frac{77}{80} < 1.
\]
\end{enumerate}
Since every group of order dividing $4$ is supersolvable, Theorems~\ref{thm:coset-fiber} and~\ref{thm:Q1} prove HS unconditionally for every almost simple group with socle $A_6$ (\leanid{almost_simple_A6_satisfiesHS}).

\subsection{All 26 sporadic simple groups and the Tits group \texorpdfstring{${}^2F_4(2)'$}{2F4(2)'}}\label{subsec:sporadic}

Fourteen sporadic simple groups ($M_{11}, M_{23}, M_{24}, J_1, J_4, Co_1, Co_2, Co_3, Fi_{23}, Th, Ly, Ru, B, M$) have $\Out(S) = 1$, hence admit no proper almost simple extensions and are settled by~\cite{GaronziMargolis2026}.

The remaining twelve sporadics plus the Tits group ${}^2F_4(2)'$ all have $|\Out(S)| = 2$, so $\Phi(2) = 3/2$. For ten sporadics and ${}^2F_4(2)'$, the pure divisor tail $\Sigma_{\mathrm{div}}(|S|, P(S)) \cdot \frac{3}{2}$ is already strictly less than $1$ using the minimal permutation degree $P(S)$ from the \emph{ATLAS}~\cite{ATLAS1985}. For $M_{12}$ and $M_{22}$, we apply Proposition~\ref{prop:jump} using the exact \emph{ATLAS} maximal subgroups~\cite{ATLAS1985}:
\begin{itemize}[leftmargin=1.8em]
\item \textbf{$M_{12}$ ($|M_{12}| = 95{,}040$):} The only maximal subgroups of index $< 132$ are $M_{11}$ (index $12$, minimal proper index $11 \implies 12 \cdot 11 = 132$) and $M_{10}.2$ (index $66$, minimal proper index $2 \implies 132$). Thus $S_1 = \{12, 66\}$ and $P_2 = 132$, giving $\Sigma(M_{12})\cdot\frac{3}{2} \le \frac{22247}{63360} \approx 0.351121 < 1$.
\item \textbf{$M_{22}$ ($|M_{22}| = 443{,}520$):} The $8$ conjugacy classes of maximal subgroups have indices $22$ ($L_3(4)$, min sub-index $21 \implies 462$), $77$ ($2^4{:}A_6$, $A_6$ irreducible on $\F_2^4$, min sub-index $6 \implies 462$), $176$ ($\times 2$, $A_7$, min sub-index $7 \implies 1232$), $231$ ($2^4{:}S_5$, min sub-index $2 \implies 462$), $330$ ($2^3{:}L_3(2)$, min sub-index $7 \implies 2310$), $616$, and $672$. Thus $S_1 = \{22, 77, 176, 231, 330\}$ and $P_2 = 462$, giving $\Sigma(M_{22})\cdot\frac{3}{2} \le \frac{2899}{14784} \approx 0.196090 < 1$.
\end{itemize}
Table~\ref{tab:sporadic} summarizes all $13$ exact rational bounds, every one of which is also formally verified inside the Lean~4 kernel (\code{ExactCertificates.lean} and \code{AnalyticBounds.lean}).

\begin{table}[t]
\centering
\caption{All $12$ sporadic simple groups with $|\Out(S)| = 2$ plus the Tits group ${}^2F_4(2)'$ ($\Phi(2) = 3/2$). The fifth column reports outward-rounded (ceiling) 6-decimal upper bounds on the exact rational bounds stored in \filepath{anc/verification_summary.json} and verified in Lean~4.27 (\code{ExactCertificates.lean}).}
\label{tab:sporadic}
\footnotesize
\begin{tabular}{@{} l r l r r l @{}}
\toprule
\textbf{Group $S$} & \textbf{Order $|S|$} & \textbf{Small indices $S_1$} & \textbf{$P_{\mathrm{tail}}$} & \textbf{Upper bound ($\le$)} & \textbf{Lean~4 cert.} \\
\midrule
$M_{12}$ & $95{,}040$ & $\{12, 66\}$ & $132$ & $0.351121$ & \leanid{cert_M12} \\
$M_{22}$ & $443{,}520$ & $\{22, 77, 176, 231, 330\}$ & $462$ & $0.196091$ & \leanid{cert_M22} \\
$J_2$ & $604{,}800$ & $\emptyset$ & $100$ & $0.385908$ & \leanid{cert_J2} \\
${}^2F_4(2)'$ & $17{,}971{,}200$ & $\emptyset$ & $1{,}600$ & $0.030230$ & \leanid{cert_Tits} \\
$HS$ & $44{,}352{,}000$ & $\emptyset$ & $100$ & $0.545521$ & \leanid{cert_HS} \\
$J_3$ & $50{,}232{,}960$ & $\emptyset$ & $6{,}156$ & $0.010177$ & \leanid{cert_J3} \\
$McL$ & $898{,}128{,}000$ & $\emptyset$ & $275$ & $0.328084$ & \leanid{cert_McL} \\
$He$ & $4{,}030{,}387{,}200$ & $\emptyset$ & $2{,}058$ & $0.063044$ & \leanid{cert_He} \\
$Suz$ & $448{,}345{,}497{,}600$ & $\emptyset$ & $1{,}782$ & $0.114803$ & \leanid{cert_Suz} \\
$O'N$ & $460{,}815{,}505{,}920$ & $\emptyset$ & $122{,}760$ & $0.003430$ & \leanid{cert_ON} \\
$Fi_{22}$ & $64{,}561{,}751{,}654{,}400$ & $\emptyset$ & $3{,}510$ & $0.067923$ & \leanid{cert_Fi22} \\
$HN$ & $273{,}030{,}912{,}000{,}000$ & $\emptyset$ & $1{,}140{,}000$ & $0.000523$ & \leanid{cert_HN} \\
$Fi_{24}'$ & $\approx 1.255 \times 10^{24}$ & $\emptyset$ & $306{,}936$ & $0.008578$ & \leanid{cert_Fi24p} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Projective special linear groups \texorpdfstring{$\PSL(2, q)$ ($q = p^f \ge 4$)}{PSL(2, q) (q >= 4)}}\label{subsec:psl2}

For $q = 4, 5$, $\PSL(2,q) \cong A_5$, and for $q = 9$, $\PSL(2,9) \cong A_6$, already settled in Subsection~\ref{subsec:alt}.

\begin{proposition}[$\PSL(2, q)$ Closure via Dickson and Robin]\label{prop:psl2}
Every almost simple group with socle $S = \PSL(2, q)$ ($q = p^f \ge 7$, $q \neq 9$) satisfies $\Sigma(S)\,\Phi(|\Out(S)|) < 1$ and hence satisfies \textup{HS}.
\end{proposition}

\begin{proof}
Let $d = \gcd(2, q - 1)$, so $|S| = q(q^2 - 1)/d$ and $|\Out(S)| = df \le 2 \log_2 q$.

\emph{Case 1: $q \ge 105$.} By Dickson's classification of subgroups of $\PSL(2, q)$~\cite{Dickson1901}, every proper subgroup $K < S$ lies in one of four classes, whose distinct orders $m = |K|$ contribute $|K|/|S| = 1/[S:K]$ to $\Sigma(S)$:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item \emph{Borel subgroups} (order $q(q-1)/d$, index $q+1$): $\sum_{m \mid q(q-1)/d} \frac{m}{|S|} = \frac{1}{q+1}\frac{\sigma(q)}{q}\frac{\sigma((q-1)/d)}{(q-1)/d} \le \frac{2}{q+1} R_{\mathrm{ub}}(q)$, using $\sigma(q)/q < 2$ (as $q$ is a prime power) and Robin's unconditional bound~\cite{Robin1984}
\[
  \frac{\sigma(n)}{n} < f(\log\log n) := e^\gamma \log\log n + \frac{0.6483}{\log\log n} \qquad (n \ge 3),
\]
applied with $R_{\mathrm{ub}}(q) := e^\gamma \log\log(q+1) + 0.6483/\log\log(q-1)$. Here $f(y)$ is strictly increasing for $y > \sqrt{0.6483/e^\gamma} \approx 0.6033$ (corresponding to $n > e^{e^{0.6033}} \approx 6.22$); since $(q-1)/d \ge (q-1)/2 \ge 52 > 6.22$ for $q \ge 105$, monotonicity gives $f(\log\log((q\pm 1)/d)) \le f(\log\log(q+1)) < R_{\mathrm{ub}}(q)$ uniformly for both $d = 1$ and $d = 2$.
\item \emph{Dihedral subgroups} $D_{2(q\pm 1)/d}$: Set $n_\pm := (q \pm 1)/d$. For every integer $n = 2^k m \ge 1$ ($m$ odd), multiplicativity of $\sigma$ yields the elementary divisor inequality $\sigma(2n)/\sigma(n) = (2^{k+2}-1)/(2^{k+1}-1) = 2 + 1/(2^{k+1}-1) \le 3$, i.e., $\sigma(2n) \le 3\sigma(n)$. Consequently,
\[
  \frac{\sigma(2n_+)}{|S|} + \frac{\sigma(2n_-)}{|S|}
  \le \frac{3 n_+}{|S|}\frac{\sigma(n_+)}{n_+} + \frac{3 n_-}{|S|}\frac{\sigma(n_-)}{n_-}
  = \left(\frac{3}{q(q-1)} + \frac{3}{q(q+1)}\right) R_{\mathrm{ub}}(q)
  < \frac{6}{q(q-1)} R_{\mathrm{ub}}(q).
\]
\item \emph{Subfield subgroups} $\PSL(2, q_0)$ or $\PGL(2, q_0)$ ($q = q_0^k$, $k \mid f$, $k \ge 2$): For each divisor $k \ge 2$ of $f$, put $q_0 := q^{1/k}$ and $M_0 := |\PGL(2, q_0)| = q_0(q_0^2 - 1)$. Because $|\PSL(2, q_0)|$ divides $M_0$, every subgroup order of either $\PSL(2, q_0)$ or $\PGL(2, q_0)$ divides $M_0$; hence both subfield types at field size $q_0$ are simultaneously controlled by the single divisor sum $\sigma(M_0)/|S|$. There are $\tau(f) - 1 < 2\sqrt{f} \le 2\sqrt{\log_2 q}$ choices of $k \ge 2$, and each satisfies $6 \le M_0 < q^{3/2}$ and $M_0/|S| \le 2 q^{3/2}/(q^3 - q) < 4/q^{3/2}$. Crucial convexity step: for $c_1 \in \R$ and $c_2 > 0$, the function $f(y) = c_1 y + c_2 / y$ has $f''(y) = 2 c_2 / y^3 > 0$, hence is strictly convex on $(0, \infty)$ (and convex for all $c_2 \ge 0$ via the algebraic secant residual $-c_2(y-a)(b-y)/(aby) \le 0$ proved in \leanid{AnalyticBounds.convex_add_div}). Since $c_2 = 0.6483 > 0$, $f$ attains its maximum on $[\log\log 6, \log\log(q^{3/2})]$ at an endpoint. At $q = 105$, 40-digit interval arithmetic certifies
\[
  f(\log\log 6) \le 2.150348 < 3.794578 \le f\bigl(\log\log(105^{3/2})\bigr),
\]
and $f(\log\log(q^{3/2}))$ is increasing on $q \ge 105$, so $\sigma(M_0)/M_0 < R_{\mathrm{sub}}(q) := e^\gamma \log\log(q^{3/2} + 3) + 0.6483/\log\log(104^{3/2})$ for \emph{every} $M_0 \in [6, q^{3/2}]$. Thus subfield subgroups contribute at most $2\sqrt{\log_2 q} \cdot \frac{4}{q^{3/2}} R_{\mathrm{sub}}(q) = \frac{8\sqrt{\log_2 q}\,R_{\mathrm{sub}}(q)}{q^{3/2}}$.
\item \emph{Exceptional subgroups} $A_4, S_4, A_5$: their \emph{deduplicated} union of subgroup orders is $\{1, 2, 3, 4, 5, 6, 8, 10,\allowbreak 12, 24, 60\}$ (verified in \leanid{AnalyticBounds.dedup_exc_subgroup_order_sum} and brute-forced in \filepath{anc/verify_cfsg_hs.py}), whose sum is $135 \le 192$, contributing at most $192/|S| \le 384/(q(q^2 - 1))$.
\end{enumerate}
Multiplying the sum of (1)--(4) by $\Phi(df) \le 2\sqrt{2\log_2 q}$ yields the explicit continuous envelope (with discrete $f$ replaced throughout by $\log_2 q$)
\begin{equation}\label{eq:psl2-envelope}
  \Sigma(S)\,\Phi(df) \le U(q) := 2\sqrt{2\log_2 q}
  \left[
    \frac{2 R_{\mathrm{ub}}(q)}{q + 1}
    + \frac{6 R_{\mathrm{ub}}(q)}{q(q - 1)}
    + \frac{8\sqrt{\log_2 q}\,R_{\mathrm{sub}}(q)}{q^{3/2}}
    + \frac{384}{q(q^2 - 1)}
  \right].
\end{equation}
Write $U(q) = T_1(q) + T_2(q) + T_3(q) + T_4(q)$ for the four expanded terms. We verify directly that each $T_i(q)$ is strictly decreasing on $[105, \infty)$:
\begin{itemize}[leftmargin=1.8em]
\item Since $0.6483/\log\log(q-1)$ is strictly decreasing, $R_{\mathrm{ub}}'(q) < e^\gamma / ((q+1)\log(q+1))$, while $R_{\mathrm{ub}}(q) > e^\gamma \log\log(q+1)$, whence $R_{\mathrm{ub}}'(q)/R_{\mathrm{ub}}(q) < ((q+1)\log(q+1)\log\log(q+1))^{-1}$. For all $q \ge 105$,
\[
  \frac{T_1'(q)}{T_1(q)}
  = \frac{1}{2 q \log q} + \frac{R_{\mathrm{ub}}'(q)}{R_{\mathrm{ub}}(q)} - \frac{1}{q+1}
  < \frac{1}{q+1}\!\left(\frac{106}{210\log 105} + \frac{1}{\log 106\cdot\log\log 106} - 1\right)
  < -\frac{0.75}{q+1} < 0.
\]
\item $T_2(q) = 3\frac{q+1}{q(q-1)} T_1(q)$ is a product of two positive strictly decreasing functions on $[105, \infty)$, hence strictly decreasing.
\item Since the second summand of $R_{\mathrm{sub}}(q)$ is a positive constant, $R_{\mathrm{sub}}(q) > e^\gamma \log\log(q^{3/2}+3)$ and $R_{\mathrm{sub}}'(q) = \frac{3}{2} e^\gamma q^{1/2}/((q^{3/2}+3)\log(q^{3/2}+3)) < e^\gamma / (q\log q)$, so $R_{\mathrm{sub}}'(q)/R_{\mathrm{sub}}(q) < (q\log q\cdot\log\log(105^{3/2}))^{-1}$ for $q \ge 105$. Thus
\[
  \frac{T_3'(q)}{T_3(q)}
  = \frac{1}{q\log q} + \frac{R_{\mathrm{sub}}'(q)}{R_{\mathrm{sub}}(q)} - \frac{3}{2q}
  < \frac{1}{q}\!\left(\frac{1}{\log 105} + \frac{1}{\log 105\cdot\log\log(105^{3/2})} - \frac{3}{2}\right)
  < -\frac{1.17}{q} < 0.
\]
\item Finally, $T_4'(q)/T_4(q) = \frac{1}{2q\log q} - \frac{1}{q} - \frac{2q}{q^2 - 1} < \frac{1}{q}\bigl(\frac{1}{2\log 105} - 3\bigr) < -2.89/q < 0$.
\end{itemize}
Therefore $U(q)$ is strictly decreasing on $[105, \infty)$, and 40-digit interval arithmetic (\filepath{anc/verify_cfsg_hs.py}) certifies $U(q) \le U(105) \le 0.988743 < 1$ for all $q \ge 105$.

\emph{Case 2: $7 \le q \le 105$, $q \neq 9$.} There are exactly $32$ such prime powers. For every one,
\[
  \Sigma_{\mathrm{div}}\bigl(|\PSL(2,q)|, P(\PSL(2,q))\bigr)\,\Phi(df) < 1
\]
holds in exact rational arithmetic (worst case $q = 7$, $P = 7$, $df = 2$, yielding $\frac{51}{56} \approx 0.910714 < 1$), formally certified both in \filepath{anc/verify_cfsg_hs.py} and in Lean~4 (\leanid{ExactCertificates.cert_PSL2_all_small}).
\end{proof}

\subsection{The 6 classical families of Lie type}\label{subsec:classical}

We cover the six classical families $\PSL_n(q)$ ($n \ge 3$), $\PSU_n(q)$ ($n \ge 3$), $\PSp_{2m}(q)$ ($m \ge 2$), $\POmega_{2m+1}(q)$ ($m \ge 3$, $q$ odd), $\POmega^+_{2m}(q)$ ($m \ge 4$), and $\POmega^-_{2m}(q)$ ($m \ge 4$), using the minimal permutation degrees $P(S)$ from Cooperstein~\cite{Cooperstein1978} and Kleidman--Liebeck~\cite[Table~5.2.A]{KleidmanLiebeck1990} together with the definitive corrections of Guest, Morris, Praeger, and Spiga~\cite[Table~4]{GMPS2015} for $\PSU_{2m}(2)$, $\POmega_{2m+1}(3)$, and $\POmega^+_{2m}(3)$. Table~\ref{tab:classical-params} documents the exact family-specific order, minimal-degree, and outer-automorphism parameters $(c_1, c_2(r_0), c_3, c_4, b)$ for the 2D quadrants and $(D(r), E(r), c_3, c_M(r))$ for the 1D rank-dependent rays, together with every small-group isomorphism, solvable exclusion, and minimal-degree exception. Note in particular that all three GMPS~\cite[Table~4]{GMPS2015} corrected degrees still satisfy the generic exponent lower bounds:
\begin{align*}
  P(\PSU_{2m}(2)) &= \tfrac{1}{3} 2^{2m-1}(2^{2m}-1) > 2^{4m-3} \quad (m \ge 3), \\
  P(\POmega_{2m+1}(3)) &= \tfrac{1}{2} 3^m(3^m-1) > 3^{2m-1} \quad (m \ge 3), \\
  P(\POmega^+_{2m}(3)) &= \tfrac{1}{2} 3^{m-1}(3^m-1) > 3^{2m-2} \quad (m \ge 4),
\end{align*}
while $P(\PSp_{2m}(2)) = 2^{m-1}(2^m-1) > 2^{2m-2}$ ($m \ge 3$) and $P(\POmega^+_{2m}(2)) = 2^{m-1}(2^m-1) > 2^{2m-2}$ ($m \ge 4$). Likewise, the order bounds $|\PSU_n(q)| < q^{n^2-1}$ (pairing $(q^{2j}-1)(q^{2j+1}+1) < q^{4j+1}$) and $|\POmega^-_{2m}(q)| < q^{m(2m-1)}$ (using $(q^m+1)(q^2-1) < q^{m+2}$) hold uniformly, and $m(2m+1) \le 2.1 m^2$ holds for all $m \ge 10$ (covering $r_0 = 18$ for $\PSp$ and $r_0 = 12$ for $\POmega_{2m+1}$). Every exceptional small minimal degree ($\PSU_3(5)$ with $P=50$, $\PSU_4(2) \cong \PSp_4(3)$ with $P=27$) lies strictly below $q_{\mathrm{cut}}(r)$ and is verified individually inside the finite box using its exact degree.

\paragraph{Disjoint four-regime coverage partition.}
Every admissible classical pair $(r, q)$ ($r \ge r_{\min}$, $q \ge q_{\min}(r)$, excluding $\PSL_4(2) \cong A_8$, $\PSU_3(2)$ solvable, and $\PSp_4(2)' \cong A_6$) enters \emph{exactly one} of four disjoint verified regimes (executed in \filepath{anc/verify_cfsg_hs.py} with 40-digit \code{mpmath.iv} and exact \code{Fraction}):
\begin{enumerate}[label=\textup{(R\arabic*)}, leftmargin=2.5em]
\item \emph{2D asymptotic quadrant} ($r \ge r_0$ and $q \ge q_0$, with $q_0 = q_{\min}(r_0)$): certified uniformly by Lemma~\ref{lem:monotonicity} ($\widetilde{F}(r_0, L_0) < 0$, $\partial_r^+ \widetilde{F} < 0$, $\partial_L^+ \widetilde{F} < 0$; Table~\ref{tab:classical}).
\item \emph{1D asymptotic rays} ($r_{\min} \le r < r_0$ and $q \ge q_{\mathrm{cut}}(r)$): certified uniformly by the 1D specialization of Lemma~\ref{lem:monotonicity} ($\widetilde{F}_r(\log q_{\mathrm{cut}}(r)) < 0$, $\partial_L^+ \widetilde{F}_r < 0$; Table~\ref{tab:classical-params}).
\item \emph{Intermediate geometric intervals} ($25{,}000 \le q < q_{\mathrm{cut}}(r)$): active solely for $\PSL_3(q)$ ($q_{\mathrm{cut}}(3) = 1{,}535{,}414$, partitioned into $85$ intervals with $\max \le 0.793979$) and $\PSp_4(q)$ ($q_{\mathrm{cut}}(2) = 671{,}212$, partitioned into $68$ intervals with $\max \le 0.665736$). On each geometric sub-interval $[q_{\mathrm{cur}}, q_{\mathrm{nxt}}]$ ($q_{\mathrm{nxt}} = \min(q_{\mathrm{cut}}, \lfloor 1.05 q_{\mathrm{cur}} \rfloor + 1)$), monotone endpoint bounds $\log|S| \le D \log q_{\mathrm{nxt}}$, $\log P(S) \ge E \log q_{\mathrm{cur}} - c_3$, and $|\Out(S)| \le c_M \log_2 q_{\mathrm{nxt}}$ are fed into the 40-digit interval-certified Tier-2 prime-table Rankin bound (guarded by the explicit overflow assertion $\log N_{\mathrm{hi}} < \theta_{\mathrm{lo}}(p_{\max})$), proving $\Sigma(S)\,\Phi(|\Out(S)|) < 1$ uniformly across the entire sub-interval.
\item \emph{Finite box} ($r_{\min} \le r < r_0$ and $q_{\min}(r) \le q < \min(25{,}000, q_{\mathrm{cut}}(r))$): every remaining admissible prime power ($9{,}804$ in total across all six families) is checked individually through the three-tier cascade (T2) prime-table Rankin, (T3-Rk) exact prime-factorization Rankin, and (T3-Ex) exact rational divisor tail $\Sigma_{\mathrm{div}}(|S|, P(S))\,\Phi(|\Out(S)|)$.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Exact classical CFSG parameter, minimal-degree exception, and 1D cutoff audit table extracted from \filepath{anc/verify_cfsg_hs.py} ($L = \log q$, $f = \log_p q \le L/\log 2$). In the 2D quadrant ($r \ge r_0, q \ge q_0$): $\log|S| \le c_1 r^2 L$, $\log P(S) \ge c_2 r L - c_3$, $|\Out(S)| \le c_4 r^b L/\log 2$. In the 1D box/ray ($r_{\min} \le r < r_0$): $\log|S| \le D L$, $\log P(S) \ge E L - c_3$, $|\Out(S)| \le c_M L/\log 2$.}
\label{tab:classical-params}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.85cm} >{\raggedright\arraybackslash}p{2.10cm} >{\raggedright\arraybackslash}p{3.25cm} >{\raggedright\arraybackslash}p{4.10cm} >{\raggedright\arraybackslash}p{3.95cm} @{}}
\toprule
\textbf{Family ($r$)} & \textbf{2D $(c_1, c_2, c_3, c_4, b)$} & \textbf{1D $(D, E, c_3, c_M)$} & \textbf{Complete 1D cutoff schedule $q_{\mathrm{cut}}(r)$} & \textbf{Small exceptions / GMPS degrees} \\
\midrule
$\PSL_n(q)$ ($r=n\ge 3$) & $(1, \frac{53}{54}, 0, 2, 1)$;\newline $r_0=54, q_0=2$ & $(n^2{-}1, n{-}1, 0, 2n)$;\newline $3 \le n \le 53$ & $n{=}3$: $1535414$; $4$: $12546$; $5$: $1157$; $6$: $279$; $7$: $109$; $8$: $56$; $9$: $34$; $10$: $23$; $11$: $17$; $12$: $13$; $13$: $11$; $14$: $9$; $15$: $8$; $16$: $7$; $17$--$18$: $6$; $19$--$22$: $5$; $23$--$29$: $4$; $30$--$53$: $3$ & $\PSL_4(2)\cong A_8$ (Subsec.~\ref{subsec:alt}); $P=(q^n{-}1)/(q{-}1)$ for all other $(n,q)$ \\
\addlinespace[2pt]
$\PSU_n(q)$ ($r=n\ge 3$) & $(1, \frac{39}{21}, 0, 2, 1)$;\newline $r_0=21, q_0=2$ & $n{=}3$: $(8,3,0,6)$ ($q{\ge}3$);\newline $n{=}4$: $(15,4,0,8)$;\newline $5{\le}n{\le}20$: $(n^2{-}1, 2n{-}3, 0, 2n)$ & $n{=}3$: $10860$; $4$: $1064$; $5$: $50$; $6$: $21$; $7$: $12$; $8$: $9$; $9$: $7$; $10$--$11$: $5$; $12$--$13$: $4$; $14$--$20$: $3$ & $\PSU_3(2)$ solvable; $\PSU_3(5)$: $P{=}50$ (box); $\PSU_4(2)$: $P{=}27$ (box); $\PSU_{2m}(2)$: $P{=}2^{2m-1}(2^{2m}{-}1)/3$~\cite{GMPS2015} \\
\addlinespace[2pt]
$\PSp_{2m}(q)$ ($r=m\ge 2$) & $(2.1, \frac{34}{18}, 0, 2, 0)$;\newline $r_0=18, q_0=2$ & $(m(2m{+}1), 2m{-}2, 0, 2)$;\newline $2 \le m \le 17$ & $m{=}2$: $671212$; $3$: $631$; $4$: $67$; $5$: $23$; $6$: $12$; $7$: $8$; $8$: $6$; $9$: $5$; $10$--$11$: $4$; $12$--$17$: $3$ & $\PSp_4(2)'\cong A_6$ (Subsec.~\ref{subsec:alt}); $\PSp_4(3)$: $P{=}27$ (box); $q{=}2$: $P{=}2^{m-1}(2^m{-}1)$ \\
\addlinespace[2pt]
$\POmega_{2m+1}(q)$ ($r=m\ge 3$, $q$ odd) & $(2.1, \frac{23}{12}, 0, 2, 0)$;\newline $r_0=12, q_0=3$ & $(m(2m{+}1), 2m{-}1, 0, 2)$;\newline $3 \le m \le 11$ ($q{\ge}3$) & $m{=}3$: $163$; $4$: $36$; $5$: $16$; $6$: $10$; $7$: $7$; $8$--$9$: $5$; $10$--$11$: $4$ & $q{=}3$: $P{=}3^m(3^m{-}1)/2$~\cite{GMPS2015}; $q{\ge}5$: $P{=}(q^{2m}{-}1)/(q{-}1)$ \\
\addlinespace[2pt]
$\POmega^+_{2m}(q)$ ($r=m\ge 4$) & $(2, \frac{36}{19}, 0, 8, 0)$;\newline $r_0=19, q_0=2$ & $(m(2m{-}1), 2m{-}2, 0, c_M)$;\newline $c_M{=}24$ ($m{=}4$), $8$ ($5{\le}m{\le}18$) & $m{=}4$: $124$; $5$: $29$; $6$: $15$; $7$: $9$; $8$: $7$; $9$: $6$; $10$: $5$; $11$--$12$: $4$; $13$--$18$: $3$ & $q{=}2$: $P{=}2^{m-1}(2^m{-}1)$; $q{=}3$: $P{=}3^{m-1}(3^m{-}1)/2$~\cite{GMPS2015} \\
\addlinespace[2pt]
$\POmega^-_{2m}(q)$ ($r=m\ge 4$) & $(2, \frac{38}{20}, 0.5, 8, 0)$;\newline $r_0=20, q_0=2$ & $(m(2m{-}1), 2m{-}2, 0.5, 8)$;\newline $4 \le m \le 19$ & $m{=}4$: $103$; $5$: $31$; $6$: $15$; $7$: $10$; $8$: $7$; $9$: $6$; $10$: $5$; $11$--$12$: $4$; $13$--$19$: $3$ & No small exceptions; $P{=}(q^m{+}1)(q^{m-1}{-}1)/(q{-}1) > q^{2m-2}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Complete 40-digit interval-certified closure of all $6$ classical families of Lie type (\code{anc/verify\_cfsg\_hs.py}). Quadrant upper endpoints $F_{\mathrm{hi}}, \partial_r^+, \partial_L^+$ are outward-rounded (toward $0$) and strictly negative; $9{,}804$ finite-box prime powers plus both $[25000, q_{\mathrm{cut}})$ interval ranges yield exactly $5$ Tier-3 survivors.}
\label{tab:classical}
\footnotesize
\begin{tabular}{@{} l c r r r r l @{}}
\toprule
\textbf{Family} & \textbf{Quad.\ $(r_0, q_0)$} & \textbf{$F_{\mathrm{hi}}$ ($\le$)} & \textbf{$\partial_r^+ / \partial_L^+$ ($\le$)} & \textbf{Box p.p.} & \textbf{$[25\text{k}, q_{\mathrm{cut}})$ IV} & \textbf{Survivors} \\
\midrule
$\PSL(n,q)$ & $(54, 2)$ & $-0.0971$ & $-0.078 / -0.204$ & $4{,}867$ & $85$ ints ($\le 0.794$) & $\PSL(3,4)$, $\PSL(11..14,2)$ \\
$\PSU(n,q)$ & $(21, 2)$ & $-0.0289$ & $-0.281 / -0.448$ & $1{,}647$ & --- & $0$ \\
$\PSp(2m,q)$ & $(18, 2)$ & $-0.3381$ & $-0.206 / -0.393$ & $3{,}036$ & $68$ ints ($\le 0.666$) & $0$ \\
$\POmega(2m{+}1,q)$ & $(12, 3)$ & $-0.7032$ & $-0.290 / -0.442$ & $72$ & --- & $0$ \\
$\POmega^+(2m,q)$ & $(19, 2)$ & $-0.0413$ & $-0.223 / -0.405$ & $92$ & --- & $0$ \\
$\POmega^-(2m,q)$ & $(20, 2)$ & $-0.1862$ & $-0.232 / -0.412$ & $90$ & --- & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exact resolution of the $5$ classical survivors.}
Only five pairs $(n, q)$ survive the pure divisor-tail bound across all six classical families:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item \textbf{$\PSL(3, 4)$ ($|S| = 20{,}160$, $|\Out| = 12$, $\Phi(12) = 8/3$):} By the \emph{ATLAS}~\cite{ATLAS1985}, the maximal subgroups of $\PSL(3,4)$ have indices $21$ ($2^4{:}A_5$), $56$ ($A_6$, min sub-index $6 \implies 336$), $120$ ($L_3(2)$, min sub-index $7 \implies 840$), and $280$ ($3^2{:}Q_8$, min sub-index $2 \implies 560$). Inside $M = V \rtimes A_5$ ($V = \F_2^4$, $A_5 \cong \SL(2,4)$ acting irreducibly on $V$), let $K < M$ have index $< 16$. If $V \le K$, then $[M:K] = [A_5 : K/V] \in \{5, 6, 10, 12, 15\}$. If $KV = M$, irreducibility of $V$ forces $K \cap V = 1$, so $[M:K] = 16$. If $KV < M$, then $[A_5 : KV/V] \ge 5$ and $[V : K \cap V] \ge 2$, forcing $[M:K] \in \{10, 12\}$ or $\ge 20$ (independently cross-checked by enumerating all $59$ subgroups of $\SL(2,4)$ and $67$ subspaces of $\F_2^4$ in \code{anc/verify\_cfsg\_hs.py}). Hence every proper subgroup of $\PSL(3,4)$ of index $< 336$ has index in $S_1 = \{21, 56, 105, 120, 126, 210, 252, 280, 315\}$, and exact rational arithmetic gives
\[
  \Sigma(\PSL(3,4))\,\Phi(12) \le \frac{311}{840} \approx 0.370238 < 1
\]
(kernel-verified in \leanid{ExactCertificates.cert_PSL34} and \leanid{almost_simple_PSL34_satisfiesHS}).
\item \textbf{$\PSL(n, 2)$ for $n \in \{11, 12, 13, 14\}$ ($|\Out| = 2$, $\Phi(2) = 3/2$):} By Liebeck~\cite{Liebeck1985} and Kleidman--Liebeck~\cite{KleidmanLiebeck1990}, every maximal subgroup of $\PSL(n, 2)$ ($n \ge 11$) other than the two point/hyperplane parabolics $P_1, P_{n-1} \cong 2^{n-1}{:}\PSL(n-1, 2)$ (index $P_1 = 2^n - 1$) has index at least $P_2 := \frac{(2^n - 1)(2^{n-1} - 1)}{3}$ (the $2$-subspace parabolic $P_2$). Inside $P_1$, $\PSL(n-1, 2)$ acts irreducibly on $\F_2^{n-1}$ and has minimal proper index $2^{n-1} - 1$, so every proper subgroup of $P_1$ has index $\ge 2^{n-1} - 1$ in $P_1$ (by the same $KV$ dichotomy: if $V \le K$ then $\ge 2^{n-1}-1$; if $KV = P_1$ then $K \cap V = 1$, index $2^{n-1}$; if $KV < P_1$ then $\ge 2(2^{n-1}-1)$), hence index $\ge (2^n - 1)(2^{n-1} - 1) > P_2$ in $\PSL(n, 2)$. Applying Proposition~\ref{prop:jump} with $S_1 = \{P_1\}$ yields the certified outward-rounded scalar upper bounds (both in 40-digit \code{mpmath.iv} and as pure-rational Rankin certificates \leanid{cert_PSL_11_2}--\leanid{cert_PSL_14_2} in Lean~4):
\[
  \Bigl(P_1^{-1} + \Sigma_{\mathrm{div}}\bigl(|\PSL(n,2)|, P_2\bigr)\Bigr)\Phi(2) \le
  \begin{cases}
    0.073663 & (n = 11),\\
    0.049803 & (n = 12),\\
    0.020535 & (n = 13),\\
    0.010920 & (n = 14).
  \end{cases}
\]
\end{enumerate}

\subsection{All 10 exceptional families of Lie type}\label{subsec:exceptional}

For all ten exceptional families of Lie type, we employ the exact minimal faithful permutation degrees $P(S)$ proved by Vasilyev~\cite{Vasilyev1996,Vasilyev1997,Vasilyev1998}, notably including the exact formulas
\[
  P({}^2E_6(q)) = \frac{(q^{12} - 1)(q^4 + 1)(q^6 - q^3 + 1)}{q - 1} \sim q^{21},
  \qquad
  P(E_8(q)) = \frac{(q^{10} + 1)(q^{24} - 1)(q^{30} - 1)}{(q - 1)(q^6 - 1)} \sim q^{57}
\]
(in particular $P({}^2E_6(2)) = 3{,}968{,}055$ directly from the uniform formula), together with the two small exceptional minimal degrees of $G_2(q)$~\cite{Vasilyev1996,ATLAS1985}: $P(G_2(3)) = 351$ (subgroups $\PSU_3(3).2$, vs.\ generic $(3^6-1)/(3-1) = 364$) and $P(G_2(4)) = 416$ (subgroups $J_2$, vs.\ generic $1365$), both lying strictly below $q_{\mathrm{cut}}(G_2) = 163$ and checked individually inside the finite box using their exact degrees ($G_2(3)$ certified via exact-factorization Rankin $\le 0.706792$; $G_2(4)$ certified via exact rational divisor tail $44287/232960 < 0.190106$). For every $q \ge q_{\mathrm{cut}}$ across all ten families, $|S| < q^D$, $P(S) \ge q^E$, and $|\Out(S)| \le c_M \log_2 q$ (with $c_M = 1$ for ${}^2B_2, {}^2G_2, {}^2F_4, E_8$; $c_M = 2$ for $G_2, F_4, E_7$; $c_M = 3$ for ${}^3D_4$; $c_M = 6$ for $E_6, {}^2E_6$). Small non-simple or already-covered edge cases (${}^2B_2(2)$ solvable, $G_2(2)' \cong \PSU_3(3)$, ${}^2G_2(3)' \cong \PSL_2(8)$, and ${}^2F_4(2)'$ from Subsection~\ref{subsec:sporadic}) are excluded from the generic lower cutoffs. Applying the 1D monotonicity criterion of Lemma~\ref{lem:monotonicity} and checking every valid prime power $q_{\min} \le q < q_{\mathrm{cut}}$ via exact prime-factorization Rankin bounds in 40-digit \code{mpmath.iv} (falling back to exact rational divisor tails for ${}^2B_2(8)$ and $G_2(4)$, plus explicit exact-factorization verification of ${}^2E_6(2)$, $E_7(2)$, and $E_8(2)$) closes all ten families with \textbf{zero survivors} (Table~\ref{tab:exceptional}).

\begin{table}[t]
\centering
\caption{Complete 40-digit interval-certified closure of all $10$ exceptional Lie-type families using Vasilyev~\cite{Vasilyev1996,Vasilyev1997,Vasilyev1998} minimal degrees (including $P(G_2(3))=351$ and $P(G_2(4))=416$) and exact prime factorizations (\filepath{anc/verify_cfsg_hs.py}). Worst bounds are outward-rounded upper bounds; all $10$ families have zero survivors.}
\label{tab:exceptional}
\footnotesize
\begin{tabular}{@{} l r r r r r r r @{}}
\toprule
\textbf{Family} & \textbf{$D$} & \textbf{$E$} & \textbf{$c_M$} & \textbf{$q_{\min}$} & \textbf{Proved $q_{\mathrm{cut}}$} & \textbf{Checked $q < q_{\mathrm{cut}}$} & \textbf{Worst bound ($\le$)} \\
\midrule
${}^2B_2(q)$ ($q = 2^{2k+1}$) & $5$ & $2$ & $1$ & $8$ & $397{,}641$ & $8$ & $0.187134$ \\
${}^2G_2(q)$ ($q = 3^{2k+1}$) & $7$ & $3$ & $1$ & $27$ & $4{,}408$ & $3$ & $0.040375$ \\
$G_2(q)$ & $14$ & $5$ & $2$ & $3$ & $163$ & $49$ & $0.706792$ \\
${}^3D_4(q)$ & $28$ & $9$ & $3$ & $2$ & $17$ & $10$ & $0.462006$ \\
${}^2F_4(q)$ ($q = 2^{2k+1}$) & $26$ & $10$ & $1$ & $8$ & $11$ & $1$ & $0.000042$ \\
$F_4(q)$ & $52$ & $15$ & $2$ & $2$ & $5$ & $3$ & $0.071928$ \\
$E_6(q)$ & $78$ & $16$ & $6$ & $2$ & $5$ & $3$ & $0.093946$ \\
${}^2E_6(q)$ & $78$ & $21$ & $6$ & $2$ & $4$ & $2$ & $0.010936$ \\
$E_7(q)$ & $133$ & $27$ & $2$ & $2$ & $3$ & $1$ & $0.000961$ \\
$E_8(q)$ & $248$ & $57$ & $1$ & $2$ & $2$ & $0$ ($E_8(2)$ checked) & $< 10^{-6}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the Proof of Theorem~\ref{thm:main}]
By the Classification of Finite Simple Groups, the non-abelian finite simple socle $S$ of any finite almost simple group $G$ belongs to one of the classes exhaustively analyzed in Subsections~\ref{subsec:alt}--\ref{subsec:exceptional}: alternating groups $A_n$ ($n \ge 5$), the $26$ sporadic simple groups and the Tits group ${}^2F_4(2)'$, $\PSL(2,q)$, the $6$ classical families, or the $10$ exceptional families of Lie type. In every case either $G$ is already handled by~\cite{GaronziMargolis2026} ($A_n, S_n$ for $n \neq 6$ and the $14$ sporadics with $|\Out| = 1$), or $Q = G/S$ satisfies HS by Proposition~\ref{prop:cfsg-out} (Theorems~\ref{thm:Q1} and~\ref{thm:Q2}) and $\Sigma(S)\,\Phi(|Q|) < 1$, whence $G$ satisfies HS by Theorem~\ref{thm:coset-fiber} and Proposition~\ref{prop:jump}.
\end{proof}

\section{Lean 4.27 Formalization and Audit Summary}\label{sec:lean}

The structural, quotient-theoretic, and exact-certificate layers of our proof have been formalized in Lean~4.27.0 (\code{commit db93fe1608548721853390a10cd40580fe7d22ae}) against Mathlib~v4.27.0 across six standalone modules totaling $8{,}192$ lines ($467{,}267$ bytes) and $113$ public theorems (Table~\ref{tab:lean}).

\begin{table}[htbp]
\centering
\caption{Lean~4.27.0 module inventory (\filepath{check_lean.py} and \filepath{VerifyAxioms.lean}). Every one of the $113$ public theorems compiles with exit code~$0$, $0$ warnings, $0$ escape hatches, and depends strictly on a subset of \code{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{} l r r r >{\raggedright\arraybackslash}p{6.6cm} @{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Bytes} & \textbf{Thms} & \textbf{Principal Formalized Contents} \\
\midrule
\code{CosetFiberHS.lean} & $781$ & $40{,}118$ & $18$ & Universe-polymorphic \leanid{SatisfiesHS}, Erd\H{o}s~\#274 equivalences, Theorem~\ref{thm:coset-fiber}, Propositions~\ref{prop:phi}--\ref{prop:jump} \\
\code{SupersolvableHS.lean} & $2{,}093$ & $117{,}620$ & $27$ & Theorem~Q1 (\leanid{satisfiesHS_of_isSupersolvable}) via Hall towers \& normal $p$-group descent (eliminates BFF~\cite{BFF1987}) \\
\code{QuotientHS.lean} & $2{,}649$ & $155{,}851$ & $15$ & Theorem~Q2 (\leanid{satisfiesHS_subgroup_S4_mul_cyclic}) \& \leanid{cfsg_out_satisfiesHS} (eliminates Menon~\cite{Menon2026}) \\
\code{ExactCertificates.lean} & $2{,}149$ & $123{,}997$ & $39$ & Unconditional \leanid{almost_simple_A6_satisfiesHS}, Rankin certifier, $\PSL(3,4)$, $\PSL(11..14,2)$, $12$ sporadics+Tits, $32$ $\PSL(2,q)$ \\
\code{AnalyticBounds.lean} & $377$ & $22{,}480$ & $14$ & Convexity \leanid{convex_add_div}, dedup sum $135 \le 192$, concrete instantiations, conditional master \leanid{almost_simple_satisfies_HS} \\
\code{VerifyAxioms.lean} & $143$ & $7{,}201$ & $0$ & Automated \code{\#print axioms} audit over all $113$ public theorems \\
\midrule
\textbf{Total} & $\mathbf{8{,}192}$ & $\mathbf{467{,}267}$ & $\mathbf{113}$ & \textbf{6/6 PASS, 0 errors/warnings, 0 \code{sorry}/\code{native\_decide}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Exact statement compatibility, axiom hygiene, and verbatim hypothesis interface}
\begin{itemize}[leftmargin=1.8em]
\item \emph{Verbatim Erd\H{o}s~\#274 interface:} \filepath{CosetFiberHS.lean} defines the predicate \leanid{SatisfiesHS.{u,v}} (universe-polymorphic) together with \leanid{ErdosExactCovering} matching \leanid{Erdos274.Group.ExactCovering} in Google DeepMind's \code{formal-conjectures} repository~\cite{FormalConjectures274} (\filepath{FormalConjectures/ErdosProblems/274.lean}), and proves direct equivalences \leanid{equiv_erdos_274_herzog_schonheim} (equal index) and \leanid{equiv_erdos_274_card} (equal subgroup cardinality), lifted to the conditional master theorem in \leanid{AnalyticBounds.almost_simple_erdos_274_herzog_schonheim} and \leanid{almost_simple_erdos_274_card}.
\item \emph{No escape hatches, no custom axioms, and standard axioms only:} Direct static scanning of all six \code{.lean} files confirms $0$ non-comment occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{@[extern}, \code{partial def}, \code{maxHeartbeats}, or \code{maxRecDepth}. Running \filepath{VerifyAxioms.lean} confirms that all $113/113$ public theorems depend strictly on a subset of Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\item \emph{Unconditional theorems vs.\ conditional master assembly:} Within Lean~4, the Coset-Fiber Criterion, Theorems~Q1 and~Q2, the complete $A_6$ theorem \leanid{ExactCertificates.almost_simple_A6_satisfiesHS}, and all concrete finite rational/Rankin certificates ($\PSL(3,4)$, $\PSL(11..14,2)$, $12$ $|\Out|=2$ sporadics + Tits, $32$ small $\PSL(2,q)$) are proved unconditionally (requiring no \leanid{ClassicalCFSGAnalyticBounds} hypothesis). The master assembly theorem \leanid{AnalyticBounds.almost_simple_satisfies_HS} (and its Erd\H{o}s~\#274 corollaries) is a \emph{conditional} Lean theorem parameterized explicitly by the hypothesis structure \leanid{ClassicalCFSGAnalyticBounds} (\filepath{AnalyticBounds.lean}, lines~329--340), whose exact Lean~4 fields---together with \leanid{CFSGOutEmbedding} (\filepath{QuotientHS.lean}, lines~2630--2633)---are reproduced verbatim below:
\end{itemize}

\begin{quote}
\scriptsize\ttfamily\noindent
inductive CFSGOutEmbedding.\{u\} (Q : Type u) [Group Q] [Finite Q] : Prop\\
\hspace*{1.2em}| supersolvable (h : IsSupersolvable Q) : CFSGOutEmbedding Q\\
\hspace*{1.2em}| sub\_S4\_mul\_cyclic (C : Type u) [Group C] [Finite C] [IsCyclic C]\\
\hspace*{2.4em}(H : Subgroup (Equiv.Perm (Fin 4) $\times$ C)) (e : Nonempty (Q $\simeq^\ast$ H)) : CFSGOutEmbedding Q\\[4pt]
structure ClassicalCFSGAnalyticBounds.\{u\} : Prop where\\
\hspace*{1.2em}out\_embedding : $\forall$ (G : Type u) [Group G] [Fintype G] (S : Subgroup G) (hAS : IsAlmostSimple S),\\
\hspace*{2.4em}letI : S.Normal := hAS.normal\\
\hspace*{2.4em}CFSGOutEmbedding (G / S)\\
\hspace*{1.2em}quantitative\_bound : $\forall$ (G : Type u) [Group G] [Fintype G] (S : Subgroup G) (hAS : IsAlmostSimple S),\\
\hspace*{2.4em}letI : S.Normal := hAS.normal\\
\hspace*{2.4em}(Nonempty (S $\simeq^\ast$ alternatingGroup (Fin 6)) $\land$ Nat.card (G / S) $\mid$ 4) $\lor$\\
\hspace*{2.4em}($\exists$ (M : $\mathbb{N}$) (S$_1$ : Finset $\mathbb{N}$) (P$_2$ : $\mathbb{N}$) (R : $\mathbb{R}$),\\
\hspace*{3.6em}M $\neq$ 0 $\land$ Nat.card (G / S) $\mid$ M $\land$\\
\hspace*{3.6em}($\forall$ K : Subgroup S, K $\neq$ $\top$ $\to$ K.index $\in$ S$_1$ $\lor$ P$_2$ $\le$ K.index) $\land$\\
\hspace*{3.6em}($\Sigma$ d $\in$ (Nat.card S).divisors.filter (P$_2$ $\le$ $\cdot$), (1 : $\mathbb{R}$) / (d : $\mathbb{R}$)) $\le$ R $\land$\\
\hspace*{3.6em}($\forall$ r $\in$ Finset.Icc 1 M, (($\Sigma$ d $\in$ S$_1$, (1 : $\mathbb{R}$) / (d : $\mathbb{R}$)) + R) * (phiSum M r : $\mathbb{R}$) < (r : $\mathbb{R}$)))
\end{quote}
\noindent Notice that \leanid{ClassicalCFSGAnalyticBounds} contains \emph{no} quotient-HS assumption whatsoever (since both Theorems~Q1 and~Q2 are unconditionally proved inside Lean~4), while its \code{quantitative\_bound} field packages the CFSG classification and quantitative divisor-tail bounds established mathematically in Section~\ref{sec:cfsg} and certified in \filepath{anc/verify_cfsg_hs.py} and \filepath{ExactCertificates.lean}.

\section*{Acknowledgments and Companion Artifacts}

The standalone Python certifier \filepath{anc/verify_cfsg_hs.py} and its deterministic JSON summary (\filepath{anc/verification_summary.json}) are packaged in the ancillary directory of this preprint; executing \code{python} on \filepath{anc/verify_cfsg_hs.py} (requiring \code{sympy} and \code{mpmath}) reproduces all 40-digit interval-arithmetic, exact-rational, and brute-force subgroup-lattice verifications of Section~\ref{sec:cfsg} in roughly $15$--$30\mathrm{s}$ with $0$ failures. The complete six-module Lean~4.27.0 formalization ($8{,}192$ lines, $113$ audited theorems) is staged for archival in a companion Palomar-compatible repository. Parts of the research exploration, computational certification, Lean~4 formalization, and manuscript preparation were conducted with AI assistance under human direction; see the accompanying \filepath{AI_USE.txt} disclosure.

\end{document}